\documentclass[11pt,a4paper]{article}
\usepackage[margin=31mm,top=29mm,bottom=30mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,lmodern}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{microtype}
\usepackage{array,longtable,booktabs,calc,xcolor}
\definecolor{ink}{HTML}{193857}
\definecolor{accent}{HTML}{126469}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=accent,bookmarksopen=false]{hyperref}
\hypersetup{pdftitle={Abel Transitions and the Limits of Arithmetic Recovery},pdfauthor={Etsuo Kato}}
\newcommand{\tightlist}{\setlength{\itemsep}{3pt}\setlength{\parskip}{0pt}}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3ex plus -.6ex}{1.3ex}{\normalfont\Large\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.4ex plus -.5ex}{.9ex}{\normalfont\large\bfseries\color{ink}}}
\def\ps@survey{\def\@oddhead{\small\color{ink}\textit{Abel Transitions and the Limits of Arithmetic Recovery}\hfill Etsuo Kato}\let\@evenhead\@oddhead
\def\@oddfoot{\hfill\thepage\hfill}\let\@evenfoot\@oddfoot}
\makeatother
\begin{document}

\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Abel Transitions and the Limits\\[4pt] of Arithmetic Recovery\par}
\vspace{11pt}
{\large Etsuo Kato}\\[3pt]
{\small\href{https://orcid.org/0009-0009-4172-0817}{ORCID 0009-0009-4172-0817}\quad 2 January 2027}
\end{center}
\begin{quotation}\small
\noindent\textbf{Abstract.}\enspace An observer can add times and convert the readings of one exponential Abel coordinate into those of another. Can the observer multiply times? We follow two constructions that give different answers to closely related questions. Comparing small increments interprets the full real exponential field and determines both exponential parameters in order. Coding the integer and fractional parts of a time separately gives a uniform finite bound on the derived length of unary boundaries, ruling out ordinary multiplication for analytic coordinates. We give proofs of the recovery statements, the passage from growth bounds to boundary bounds, and the transfer to the time line. The main analytic input is isolated as a theorem on bounded shifts and a conjugacy. We compare the resulting obstruction with the o-minimal two-group problem, finite growth tests and rigidity of interpolation. A smooth modification encodes reciprocals and shows where the analytic conclusion can fail.


\end{quotation}
\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<6\baselineskip\newpage\fi
\section{1. What information does a transition retain?}\label{what-information-does-a-transition-retain}

\subsection{1.1. The experiment}\label{the-experiment}

Fix distinct real numbers \(p,q\). Write
\[
 E_r(x)=\exp(x)-r,\qquad E=E_q,\qquad \delta=q-p.
\]

Let \(A,B\) solve the equations
\[
 A(E_p x)=A(x)+1,\qquad B(E x)=B(x)+1.
 \tag{1}
\]

For the basic recovery results we require \(C^2\) functions with positive derivatives on invariant open right rays. We work on a common subray whenever necessary. Invariance of the intersection follows here since each map moves every point of its own ray to the right, by (1) and strict increase. Iteration makes both ranges unbounded. Write
\[
 X=B^{-1},\quad H=A\circ X,\quad
 \mathcal M=(\mathbb R,<,+,\operatorname{graph}H).
\]

The domain of the graph is the image under \(B\) of the common domain. Variables of this structure are called \textbf{times}. The available operation converts \(B\)-time to \(A\)-time at the same argument. For example, if \(H(t)=s\), the assertion \(H(t+1)=s+1\) would equate \(A(E_q X(t))\) and \(A(E_p X(t))\). It is false at every sufficiently large \(t\). The small discrepancy in this failed test will provide most of the positive information.

A tail is an interval containing all sufficiently large reals, with assertions about germs understood up to eventual equality. We allow real parameters unless specified. A definable family has one formula, with the indices ranging over a definable set. A real number definable with an arbitrary real parameter would be uninteresting. In parameter recovery the auxiliary choices used to present a field can vary, and the numerical outputs are independent of them. We make a separate parameter-free assertion for the time unit.

The \textbf{analytic hypotheses} used for the global negative theorem are stronger. There is a common invariant ray \(I=(c,\infty)\) with \(c\) finite. Both coordinates are analytic on a neighborhood of \([c,\infty)\), with positive derivatives on \(I\). The entire graph over \(B(I)\) is included. An uncontrolled graph near a missing endpoint could contain information invisible on every late ray. Section~10 identifies precisely where the endpoint condition enters.

For example, at parameter \(1\) a periodic perturbation of an Abel coordinate gives a function \(A_\epsilon\) for which \(x^2 A_\epsilon'(x)-2\) alternates in sign along a sequence decreasing to zero \cite[Example~1.6]{CKP}. Its infinitely many isolated zeros are definable in the real field expanded by \(A_\epsilon\) on \((0,\infty)\), so this expansion fails o-minimality. The restriction to \([1,\infty)\) gives an o-minimal expansion. This example concerns a single coordinate over the field. Whether the endpoint hypothesis can be dropped for the transition graph requires a separate argument.

\subsection{1.2. Three copies of the real line}\label{three-copies-of-the-real-line}

The following notation distinguishes the three roles of a real number.

\begingroup\small\renewcommand{\arraystretch}{1.19}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.21}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.23}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.56}}@{}}
\toprule
\begin{minipage}[b]{\linewidth}\raggedright
Space
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Coordinate
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
How it enters the proof
\end{minipage} \\
\midrule
\endhead
\bottomrule
\endlastfoot
Time & \(t\) & Order, addition and the partial graph are given. \\
Argument & \(x=X(t)\) & We use ordinary analysis here to prove estimates. \\
Slope field & \(u\in K\) & A quotient of a definable set carries ordered field operations. \\
\end{longtable}\endgroup

An interpretation represents elements by equivalence classes of tuples, with definable relations on representatives invariant under their replacement. A formula over the quotient expands to a formula on tuples. Numerical slope identifies \(K\) with \(\mathbb R\) externally. We use that identification in estimates. Its graph from time to \(K\) is precisely one of the relations at issue.

Let \(\mathsf M\) denote definability of the graph of the usual product on time. Let \(\mathcal M^\natural\) expand \(\mathcal M\) by every real-analytic function restricted to a compact box on a neighborhood of which it is analytic, extended by zero outside, and every subset of every finite power of the time integers.

\textbf{Survey theorem 1.1} (\cite{5,11,15,29,30}). Under the basic hypotheses the time unit is uniformly definable without parameters. The transition interprets the real exponential field and determines \((p,q)\) in its numerical presentation. Under the analytic hypotheses the time integers are definable. For every unary family \(D_a\) in \(\mathcal M^\natural\) there exists a finite \(r\), independent of \(a\), such that
\[
 (\partial D_a)^{(r)}=\varnothing.
 \tag{2}
\]

Here \(F^{(0)}=F\) and \(F^{(i+1)}\) is the set of accumulation points of \(F^{(i)}\). Consequently \(\mathsf M\) fails even in \(\mathcal M^\natural\).

The final inference is short. With multiplication and the integers, the ratios of integers with positive denominator form a definable dense countable set. Its boundary is \(\mathbb R\), unchanged by derivation. The greater part of the negative argument concerns why (2) survives \emph{real quantifiers} and the unbounded domain of \(H\).

\textbf{Proposition~1.2 (transport).} Once the slope construction of Section~4 is available, \(\mathsf M\) is equivalent to the existence of a definable increasing additive bijection \(J\) from time to \((K,+_K)\).

\emph{Proof.} Normalize \(J\) by dividing its values by \(J(1)>0\) in \(K\). In numerical coordinates the normalized map fixes integers by addition, rationals by divisibility and reals by order density. Thus \(J(t)J(s)=J(r)\) for the normalized map defines \(ts=r\). Conversely, given the time product, take the slope of \(h\mapsto th\) at zero. Section~4 provides the required uniform passage to its class.~\(\square\)

The normalization uses a single nonzero field element. No independent choice of a scale at every time is permitted. The increasing bijection between tails constructed in Section~5 has a different growth rate and does not meet this test.

\subsection{1.3. How to read the proofs}\label{how-to-read-the-proofs}

Sections~2--5 prove the positive half and the analytic nonconstancy needed to find the integers. Section~6 develops tests for multiplication. Sections~7--10 prove the negative half from an explicit analytic input. Section~11 compares the two-group question with interpolation. Sections~12--13 treat smooth examples and consequences for definable families. Section~14 and the appendix record provenance, limitations and open questions.

We use elementary facts about o-minimal structures, in particular cell decomposition, eventual monotonicity of unary functions and existence of their extended limits. An expansion of the ordered line is o-minimal if each definable unary set is a finite union of intervals and points. In the d-minimal setting used here each unary fiber is the union of its interior and at most finitely many discrete pieces, with a common bound for the family. A discrete set may have accumulation points outside itself. For the origins of d-minimality see Miller \cite{Mi}, and for a systematic treatment over ordered fields see Fornasiero \cite{Fo}. We will prove the uniform bound on the time line directly. We explicitly identify deeper results used without proof. All results are presented for exposition, including the deductions and alternative proofs.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<6\baselineskip\newpage\fi
\section{2. Origins and scope of the problem}\label{origins-and-scope-of-the-problem}

\subsection{2.1. From powers to exponential maps}\label{from-powers-to-exponential-maps}

For \(b>1\) set \(\lambda=\log b\) and \(\tau_b(z)=\lambda z+\log\lambda\). A direct computation gives
\[
 \tau_b(b^z)=\exp(\tau_b(z))+\log\lambda.
\]

Thus the parameter in our convention is \(-\log\log b\). In particular \(b>e^{1/e}\) corresponds to \(r<1\). The minimum of \(E_r(x)-x\) is \(1-r\), attained at zero. At or above the critical value one can still work to the right of all fixed points. Arguments using escape on a ray therefore cover more than the case of global escape.

Kneser's construction \cite{Kn} and the analytic results surveyed by \cite{1} provide the background for distinguished fractional iterates. Here we do not require a canonical choice. If \(\gamma\) is increasing with \(\gamma(t+1)=\gamma(t)+1\), then \(\gamma\circ A\) also solves (1). For instance
\begingroup\postdisplaypenalty=10000
\[
 \gamma(t)=t+\frac{\epsilon}{2\pi}\sin(2\pi t),
 \qquad |\epsilon|<1
\]\endgroup
has positive derivative. Replacing the two coordinates independently changes \(H\) into \(\gamma_A\circ H\circ\gamma_B^{-1}\). Neither \(\gamma_A\) nor \(\gamma_B\) is supplied to the observer. Even the limiting phase changes. This freedom will account for the sharp difference between smooth and analytic coordinates.

There is another distinction in passing from tetration to (1). Changing the spatial normalization for each base separately need not preserve the operation of comparing at the \emph{same} spatial argument. A transition of two original tetrations may acquire an intervening affine change of argument. Results about an affine normalization in an ambient field do not, by themselves, give definitions in the language of one partial graph.

\textbf{An explicit pair above the critical parameter.} We apply the classical Kœnigs linearization \cite{Ko} to the contracting inverse branch and then continue the resulting coordinate along the real ray. For \(r>1\) the larger root \(x_r\) of \(e^x-r=x\) is positive, with multiplier \(\lambda_r=e^{x_r}>1\). On its right the inverse \(L_r(y)=\log(y+r)\) satisfies \(x_r<L_r(y)<y\), so \(L_r^{\circ n}(y)\downarrow x_r\).

To see the local linearization directly, center \(L_r\) at \(x_r\) and write \(F(z)=L_r(x_r+z)-x_r=\mu z+O(z^2)\), where \(\mu=\lambda_r^{-1}\). Choose \(\mu<\rho<\sqrt\mu\). On a small complex disk using the local logarithm, \(|F(z)|\le\rho|z|\). Consecutive terms of \(\mu^{-n}F^{\circ n}(z)\) differ by at most \(C\mu^{-1}(\rho^2/\mu)^n|z|^2\). Their locally uniform limit \(S\) is holomorphic, real on the real axis, with \(S'(0)=1\) and \(S(F(z))=\mu S(z)\). For \(y>x_r\) put
\begingroup\postdisplaypenalty=10000
\[
 \sigma_r(y)=\lambda_r^n S(L_r^{\circ n}(y)-x_r),
 \qquad C_r(y)=\frac{\log\sigma_r(y)}{\log\lambda_r},
\]\endgroup
taking \(n\) sufficiently large. The local identity makes the value independent of this choice. A single \(n\) works on a neighborhood of each \(y\), and \(S\) and \(S'\) are positive just to the right of zero. Thus \(\sigma_r\) is positive and real analytic with positive derivative. Since \(\sigma_r(E_r y)=\lambda_r\sigma_r(y)\), \(C_r\) is an Abel coordinate. For any distinct \(p,q>1\) take \(A=C_p\), \(B=C_q\) and \(c>\max(x_p,x_q)\). Both functions then extend analytically across the chosen endpoint.

\textbf{Existence for all parameters.} For every real \(r\), \cite[Lemma~1.4 and Remark~1.7]{CKP} give a real-analytic Abel coordinate with positive derivative on a right ray. Choose \(c\) strictly inside both rays and sufficiently large that \(E_p\) and \(E_q\) move every point of \([c,\infty)\) to the right. The resulting restrictions meet the analytic hypotheses for every pair \(p\ne q\).

\subsection{2.2. Oscillation, fields and definability}\label{oscillation-fields-and-definability}

The observations that motivate the problem have different logical strengths.

\begin{itemize}
\tightlist
\item
  The incompatibility theorem of Paulsen and Cowgill \cite{PC}, discussed in \cite{5}, concerns distinguished tetrations in a common Hardy field. A nonzero germ in such a field has an eventual inverse and hence, for continuous representatives, an eventual sign.
\item
  Justus \cite[Theorem~5.7]{Ju} derives a phase law for mixed-base tetration under the real-channel and growth assumptions there. The displacement in that paper includes the mean shift. Its centered periodic part alone would lose that constant. The sequel \cite[Theorems A, C and D]{Ju2} treats the induced circle map. Paper III \cite[Lemmas~1--2 and Corollary~3]{Ju3} explains why one can stop the logarithmic chain at a fixed level and why the positivity condition must respect the height offset. The account in \cite{5} credits the unsigned note \cite{TKG} with the fixed-disk argument for nowhere analyticity in the Kneser case. We follow \cite{5} for the attribution to \cite{TKG}. A periodic limit could in principle be constant. Section~3 rules this out using a complex orbit.
\item
  The half-line theorem of \cite{5} turns a nonconstant drift into a definable lattice. For distinct bases \(b,c>e^{1/e}\) and analytic tetrations in the sense of \cite[Theorem D, ``Two bases suffice'']{5}, addition and the two separate partial functions already define order, multiplication and the integers without parameters. The single graph retains the lattice but loses that route to multiplication.
\item
  Chernikov, Kaplan and Padgett \cite[Section~8]{CKP} allow arbitrary real parameters and any invariant right half-line for each analytic coordinate. Thus their Theorem~8.3 applies to every pair under our analytic hypotheses. If \(A-B\) has even an extended real limit at infinity, then \(p=q\) and the difference is constant. In particular, if the periodic function \(P\) of Proposition~3.2 were constant, then \(A(x)-B(x)=H(B(x))-B(x)\) would tend to that constant since \(B(x)\to\infty\). This proves nonconstancy independently for \(p\ne q\). The same rigidity excludes joint o-minimal definability of the two tails \cite[Corollary~8.4]{CKP}. Neither conclusion supplies the uniform bound (2).
\end{itemize}

To see how oscillation enters, suppose the limiting displacement \(P\) has minimum \(a\) and maximum \(b>a\). For \(a<d<b\) choose two phases giving values strictly on opposite sides of \(d\). Uniform convergence on translated periods yields both signs of \(H(t)-t-d\) arbitrarily far out. Thus even a single such transition cannot be definable in an o-minimal expansion of the ordered additive group. Nothing in this sign argument produces products of two variable times.

\subsection{2.3. Which results about expansions apply?}\label{which-results-about-expansions-apply}

A structure is \textbf{of field type} if it defines on some open interval an ordered field isomorphic to the real field. The work of Hieronymi and Walsberg \cite{HT} relates this property to nonlinear smooth functions and the ability to define a dense set with an ordering of type \(\omega\). Sections~4 and 6 show how the transition supplies both a field chart and a way to decode compact sets when such a dense ordering exists. Hieronymi's closed-discrete-set criterion \cite{Hi} instead starts in an expansion of a field. It can be applied on the slope side only after the relevant data have been placed there.

The distinction matters for the theorem on Miller's conjecture \cite{HW}. Its hypothesis concerns an expansion of the real \textbf{field} omitting the numerical integers. We will have a time structure defining all integer predicates, and an induced expansion of a field in which the numerical integers cannot be defined. Confusing those integer sets would reverse the intended argument. Some proofs in \cite{11,26,28} invoke results about field expansions. The proof of (2) below and our direct proof for the smooth example do not require \cite{HW}.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<6\baselineskip\newpage\fi
\section{3. Drift, separation and the time unit}\label{drift-separation-and-the-time-unit}

\subsection{3.1. Derivative estimates on a ray}\label{derivative-estimates-on-a-ray}

Write \(J_C=C''/C'\) for a coordinate \(C\) with parameter \(r\), and put \(L_r(y)=\log(y+r)\) on a late ray. Differentiation of (1) gives
\[
 C'(y)=\frac{C'(L_r y)}{y+r},\qquad
 J_C(y)=\frac{J_C(L_r y)-1}{y+r}.
 \tag{3}
\]

\textbf{Lemma~3.1.} On a late ray \(C'=O(1/y)\), \(J_C(y)\sim-1/y\) and \(\log C'(y)=O(\log y)\). Uniformly for bounded \(z\),
\[
 C'(y+z)/C'(y)=1+O(1/y).
\]

\emph{Proof.} Choose a large \(a\) with \(E_r(x)>x+1\) for \(x\ge a\) and \(y+r>2\) for \(y\ge E_r(a)\). The iterates of \([a,E_r(a)]\) cover the ray. On this compact interval the derivative and \(J_C\) are bounded. In (3) the first bound persists and the second persists after enlarging it to at least one. Substitution gives \(C'=O(1/y)\) and \(J_C=O(1/y)\). Since \(L_r y\to\infty\), substitution again gives the equivalent. Integrate \(J_C\) on a long interval for the logarithmic bound and on a bounded interval for the ratio.~\(\square\)

Set \(D(t)=H(t)-t\), \(x=X(t)\), and
\[
 d(t)=|D(t+1)-D(t)|=\mathcal D(x),\qquad
 \mathcal D(x)=\left|\int_{-p}^{-q} A'(e^x+v)\,dv\right|.
\]

The signed increment has sign \(-\operatorname{sgn}\delta\). Lemma~3.1 and \(A'(E_p x)=e^{-x}A'(x)\) give
\[
 \mathcal D(x)=|\delta|e^{-x}A'(x)(1+O(e^{-x})),\qquad
 (\log\mathcal D)'(x)\longrightarrow-1.
 \tag{4}
\]

Indeed the logarithmic derivative is a weighted mean of \(e^x J_A(e^x+v)\) over the fixed interval with positive weights. Their common limiting value is uniform there. Differentiating the asymptotic error in the first estimate would require extra justification.

\subsection{3.2. Convergence with its first derivative}\label{convergence-with-its-first-derivative}

\textbf{Proposition~3.2} (from \cite[Lemma~3.1 and Proposition~4.1]{11}). There is a \(C^1\) periodic \(P\) of period one with \(D(t)-P(t)\to0\). The lift \(\alpha(t)=t+P(t)\) is an increasing \(C^1\) diffeomorphism with derivative bounded above and away from zero. For \(r(t)=|D(t)-P(t)|\),
\[
 r(t)=\sum_{j\ge0}d(t+j)\sim d(t).
 \tag{5}
\]

For every fixed \(s>0\), \(d(t+s)/d(t)\to0\).

\emph{Proof.} On a tail \(X'=1/B'(X)\to\infty\), so \(X(t+s)-X(t)\to\infty\). Integrate (4), using an upper bound \(-1/2\) for the logarithmic derivative. This proves separation, in particular for \(s=1\). Eventually the successive defect ratios are below \(1/2\) uniformly. The telescoping series for \(D(t+n)\) converges uniformly for \(t\) on a late compact period. Matching endpoints give a continuous periodic limit, and the common sign gives (5). For the equivalent, the sum after its first term is bounded by \(2d(t+1)\).

To control the derivative use \(H'=A'(X)/B'(X)\) and cancel the derivatives of the two exponential maps. Then
\[
 \frac{H'(t+1)}{H'(t)}
 =\frac{A'(E_q x)}{A'(E_p x)}=1+O(e^{-x}).
\]

The logarithms are uniformly summable on translates of a fixed late period since \(X(t+1)>X(t)+1\) there. The positive derivatives therefore converge along integer translates to a continuous periodic function bounded away from zero. Integrating on a period identifies it with \(\alpha'\). Since \(\alpha'\) is positive, the lift is strictly increasing and has a local \(C^1\) inverse at each point of its image. The identity \(\alpha(t+1)=\alpha(t)+1\) makes it onto, so these local inverses give a global \(C^1\) inverse.~\(\square\)

\textbf{Scope of the attribution.} The periodic limit and residual estimate (5) are the parts of \cite[Lemma~3.1]{11} used here. The local uniform convergence of \(H'(n+u)\) to \(1+P'(u)>0\) is in \cite[Proposition~4.1]{11}. The preceding argument deduces the \(C^1\) diffeomorphism under our \(C^2\) hypotheses. For \(C^\infty\) coordinates, \cite[Lemma~4.2]{11} also gives convergence in all derivative orders on compact intervals.

\textbf{Comparison with the circle-map theorem.} The identity \(\alpha(t+1)=\alpha(t)+1\) induces an orientation-preserving \(C^1\) diffeomorphism on \(\mathbb R/\mathbb Z\). This conclusion overlaps with \cite{Ju2} for mixed-base phases. There the phase laws in both orders give inverse circle homeomorphisms. Differentiability in both directions then forces positive derivatives by the chain rule. Theorem D of \cite{Ju2} also gives a one-direction derivative product under strengthened channel assumptions. Here the product is obtained directly from \(A'(E_q x)/A'(E_p x)\) at arguments of fixed separation. It uses neither a second phase law nor a distinguished tetration. Section~2.1 explains the intervening affine change that must be tracked when comparing the two settings.

A geometric feature of (5) is that the tail is almost a single term. For a general uniformly summable series this may fail. For example the tail of \(\sum n^{-2}\) has order \(n^{-1}\). The stronger separation here will select a unit without knowing the least period.

\subsection{3.3. Why analytic drift cannot be constant}\label{why-analytic-drift-cannot-be-constant}

We give details of the analytic step since the failure of a constant drift is indispensable for several tests. This is the argument of \cite{5} with its preimage construction, following \cite{TKG} for propagation.

\textbf{Lemma~3.3.} On a sufficiently late ray define \(g=A^{-1}\circ\alpha\circ B\). Then
\[
 g(E_q x)=E_p(g(x)),\qquad g(x)-x=O(e^{-x}).
 \tag{6}
\]

\emph{Proof.} The functional equation follows from the lift property. By (4)--(5) the absolute difference of \(A(g(x))\) and \(A(x)\) is asymptotic to \(|\delta|e^{-x}A'(x)\). On \([x-1,x+1]\) the derivative is uniformly equivalent to \(A'(x)\). Comparing first with the two endpoints traps \(g(x)\) in this interval. The mean value theorem now proves the estimate.~\(\square\)

\textbf{Theorem~3.4} (\cite{5}, half-line nonanalyticity). For analytic coordinates \(P\) is nowhere real analytic.

\emph{Proof.} Suppose \(P\) analytic on an open interval. By periodicity and the inverse function theorem, \(g\) is analytic near some arbitrarily large \(u\). Put \(f=E_q\), \(h=E_p\), \(M=u+2\), \(C=|p|+|q|+2\) and \(F(x)=e^x+C\). Choose a closed disk of radius \(0<r_0<1\) about \(u\) on which \(g\) extends holomorphically to a neighborhood and \(|z|,|g(z)|<M\). On the central slit \([a,2u-a]\), \(a=u-r_0/2\), (6) bounds
\begingroup\postdisplaypenalty=10000
\[
 e_n(z)=h^{\circ n}(g(z))-f^{\circ n}(z)
\]\endgroup
by \(C_1\exp(-f^{\circ n}(a))\) in modulus. On the full disk the bound is \(2F^{\circ n}(M)\) by iteration of the triangle inequality.

For clarity, the logarithm of the second bound is \(o(f^{\circ n}(a))\). Set \(a_j=f^{\circ(j+1)}(a)\) and \(b_j=F^{\circ j}(M)\). Initially \(a_0>b_0+1\). A gap above one gives at the next step a gap at least \((e-1)e^{b_j}-|q|-C\), which stays above one and diverges. Thus \(b_{j+1}/a_{j+1}\to0\) and \(\log(2b_{j+1})=b_j+O(1)=o(a_j)\). The two-constants theorem for \(\log|e_n|\) in the slit disk now gives \(e_n(z)\to0\) at each fixed interior point off the slit. The harmonic measure of the slit is strictly positive at each such point.

We need just one off-axis point whose orbit eventually stops. The entire function \(e^z-q-z\) has a zero \(\zeta\). Otherwise Hadamard factorization for a zero-free entire function of order one gives \(e^{az+b}\), impossible upon differentiating twice and substituting back. Let \(x_j=f^{\circ j}(u)\) and use the principal \(L(z)=\operatorname{Log}(z+q)\). Choose \(k\) with \(|2\pi k-e^{x_n}|\le\pi\). Then
\[
 y_n=L(\zeta+2\pi i k)=x_n+i\pi/2+O(e^{-x_n}),
 \qquad f^{\circ2}(y_n)=\zeta.
\]

On \(\Re z\ge x_j-1\), \(j\ge1\), the real part of \(z+q\) is at least \(e^{x_{j-1}}-1\). Hence \(L\) maps this half-plane into the preceding one and has Lipschitz constant at most \(1/2\) there for large \(u\). Pulling \(y_n\) back \(n\) times gives a nonreal point within \(2^{1-n}\) of \(u\). Fix one such point \(z_*\) inside the disk. Now let the iteration index tend to infinity with \(z_*\) fixed. Since the \(f\)-orbit is eventually \(\zeta\), the \(h\)-orbit of \(g(z_*)\) tends to \(\zeta\). Continuity gives \(h(\zeta)=\zeta=f(\zeta)\), contrary to \(p\ne q\).~\(\square\)

This argument uses neither a description of the full Julia set nor a lower bound on the radii of analytic continuation along a real orbit. The fixed disk and the order of the two choices of indices avoid both issues.

\subsection{3.4. A formula without a named unit}\label{a-formula-without-a-named-unit}

Define \(\Lambda(s)\) by \(D(t+s)-D(t)\to0\) as \(t\to\infty\). This is an additive order formula, using quantifiers over a tolerance and a threshold. Every period satisfies it. Conversely, along \(t=n+u\) it implies \(P(u+s)=P(u)\) for each \(u\). The integers used in this verification are external. Hence
\[
 P(u)=\lim_{\substack{s\to+\infty\\\Lambda(s)}}D(u+s).
\]

The set of periods is unbounded even for a constant function. Thus both \(P\) and \(r\) are available without naming one. For nonconstant \(P\), the closed group of periods is proper. Arbitrarily small positive periods would approximate every shift by integer multiples. Its least positive element therefore exists and divides one, giving \(\Lambda=(1/m)\mathbb Z\) for some fixed positive integer \(m\). Taking \(m\)-fold sums of the \emph{same} element gives the time integers for this transition.

\textbf{Theorem~3.5} (\cite[Theorem~5.1]{11}). Uniformly for all basic pairs,
\begingroup\postdisplaypenalty=10000
\[
 1=\inf\{s: W(t+s)<r(t)\text{ eventually}\},
 \tag{7}
\]\endgroup
where \(W(t)\) is the unique positive \(v\) satisfying \(2r(t+v)=r(t)\) wherever it exists uniquely.

\emph{Proof.} By (4)--(5) every summand is strictly decreasing on a common tail, so \(r\) strictly decreases there to zero. Existence and uniqueness follow by continuity. The quotient \(d(t+W(t))/d(t)\) tends to \(1/2\). Integrating (4) first bounds the argument displacement by \(2\log 2+o(1)\) and then shows it tends to \(\log 2\). Lemma~3.1 yields
\[
 W(t)\sim(\log 2)B'(X(t)).
\]

On the other hand \(d(t-1)=|A(x+\delta)-A(x)|\sim|\delta|A'(x)\). Proposition~3.2 bounds \(A'(x)/B'(x)\) above and away from zero on a tail. Therefore \(W(t+s)\) is comparable to \(d(t+s-1)\). Separation shows that \(W(t+s)/r(t)\) tends to zero for \(s>1\) and to infinity for \(s<1\). This proves (7).~\(\square\)

Here \(2r\) abbreviates \(r+r\). The definition uses the greatest lower bound predicate, and tail comparisons require the graph values to exist. The endpoint may or may not pass the comparison. No period index, cutoff or numerical constant one occurs on the right of (7).

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<6\baselineskip\newpage\fi
\section{4. Constructing an exponential field}\label{constructing-an-exponential-field}

\subsection{4.1. Comparing derivatives using only order}\label{comparing-derivatives-using-only-order}

The derivative of a definable function need not be a time-valued definable function. In particular the expression \((f(h)-f(0))/h\) uses a variable divisor. The construction in \cite[Lemma~1]{15} first obtains a relation comparing derivatives.

\textbf{Lemma~4.1 (slope chart).} There is an interpreted ordered real field \(K\) in which a definable family of differentiable time germs vanishing at zero has a definable map assigning to each germ its numerical slope there.

\emph{Proof.} An affine tail of \(H\) would give a constant \(d\), incompatible with (4). Thus \(H''\) has strict constant sign on some bounded open interval \(I_0\). For \(a,b\in I_0\) let
\[
 G_{a,b}(h)=H(a+h)-H(a)-H(b+h)+H(b).
\]

The possible derivatives are differences of elements of the open interval \(H'(I_0)\). They contain an interval about zero. The sign is read by ordering \(a,b\) in the orientation determined by the sign of \(H''\).

For any germ \(f\) as above define a positive test by existence of a positive member of this comparison family, meaning one with positive derivative, for which
\begingroup\postdisplaypenalty=10000
\[
 G_{a,b}(h)<f(h)\qquad(0<h<\epsilon)
\]\endgroup
for some \(\epsilon>0\). If \(f'(0)>0\), choose a strictly smaller positive comparison slope. Conversely division by positive \(h\) in the external proof gives \(f'(0)\ge G'_{a,b}(0)>0\). Applying the test to \(f-g\) and \(g-f\) detects equality as well as strict order. Mere eventual positivity would misclassify \(h^2\).

Use quadruples \((a,b,u,v)\) in \(I_0^4\), \(u\ne v\), representing
\begingroup\postdisplaypenalty=10000
\[
 V=G_{a,b}\circ G_{u,v}^{-1}
\]\endgroup
near zero. Restrict the inner graph before inversion to the interval where both shifted arguments stay in \(I_0\). Its derivative there has fixed nonzero sign, so the inverse graph is uniform. Every real slope occurs as a quotient of two differences with nonzero denominator. Identify quadruples by equality of slopes. To define addition compare a proposed output with the sum of two representatives. For multiplication use composition. The chain rule proves independence of representatives. Zero and one are represented by the zero and identity germs. The same comparison with \(f\) proves the family assertion.~\(\square\)

In particular \(a\mapsto H'(a)\) is a definable homeomorphism from \(I_0\) to an open field interval, possibly reversing orientation. A bounded subinterval of that image is definably homeomorphic over \(K\) to the whole field, for example by rescaling to \((-1,1)\) and applying \(u/(1-|u|)\). Pulling back supplies a field on a time interval. Its addition on that interval is a transported operation.

\subsection{4.2. Halving windows}\label{halving-windows}

Now that one is available, \(d\) itself is definable. Use its own width \(w(t)>0\) defined by \(2d(t+w(t))=d(t)\). The proof of Theorem~3.5 gives \(w(t)\sim B'(x)\log 2\). More generally,
\[
 \frac{s(t)}{w(t)}\longrightarrow u
 \quad\Longrightarrow\quad
 \frac{d(t+s(t))}{d(t)}\longrightarrow 2^{-u}.
 \tag{8}
\]

To check (8), first keep a signed spatial displacement \(z\) fixed. The ratio \([B(x+z)-B(x)]/w(t)\) tends to \(z/\log 2\). Substitute \(z=u\log 2\pm\epsilon\) to bracket \(X(t+s(t))-x\). Sending \(\epsilon\) to zero gives \(u\log 2\). Integration of (4) on these bounded signed displacements gives the claim. In particular negative slopes are allowed. There is no assumption of uniformity in unbounded \(u\).

\textbf{Theorem~4.2} (\cite[Theorem~2]{15}). The numerical real exponential on \(K\) is definable.

\emph{Proof.} For each \(u\in K\) form a subset \(C_u\) of \(K\) by accepting \(v\) if there exist representatives \(V_u,V_v\) for which eventually
\[
 d(t+V_u(w(t)))<V_v(d(t)).
\]

The representatives are fixed before the eventual quantifier. Both inputs tend to zero. Divide by \(d(t)\) externally. The left ratio tends to \(2^{-u}\) by (8) and the right one to \(v\). Hence
\[
 (2^{-u},\infty)\subseteq C_u\subseteq[2^{-u},\infty).
\]

Taking the infimum defines \(2^{-u}\). Negating the argument gives \(2^u\). Its derivative at zero can now be computed by the field limit and equals \(\log 2\). Divide the input by this constant to obtain \(\exp_K\), and invert on the positive cone for \(\log_K\).~\(\square\)

There are two logically different limits here. The window test uses inequalities between times. The rescaling differentiates a field function with field division. Both use a definable order, so neither step requires an operation mixing a field scalar with an arbitrary time.

\subsection{4.3. A useful check on the quantifiers}\label{a-useful-check-on-the-quantifiers}

For a fixed slope \(u\) the germs \(h\mapsto uh+Mh^2\) have the same derivative for all real \(M\). At any fixed \(h>0\) their values fill the line if \(M\) varies. This external example illustrates the danger of placing the representative quantifier inside the testing limit. The proof only compares fixed representatives, for which the first-order error eventually becomes small. It does not require a uniform modulus of differentiability of the entire family.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<6\baselineskip\newpage\fi
\section{5. Two parameters from two limits}\label{two-parameters-from-two-limits}

\subsection{5.1. A clock with controlled error}\label{a-clock-with-controlled-error}

Fix \(a\in I_0\). For small positive times \(h\) put
\[
 \phi(h)=|H'(a+h)-H'(a)|\in K,\qquad c_a=|H''(a)|>0.
\]

Numerically \(\phi(h)=c_a h(1+o(1))\) and \(\phi'(h)\to c_a\). Define field-valued functions
\[
 Y(t)=-\log_K\phi(d(t)),\qquad U(t)=Y(t)-Y(t-1).
\]

\textbf{Proposition~5.1} (\cite[Theorem~3]{15}). On a tail \(Y\) is an increasing \(C^1\) bijection onto a field tail. Externally, with \(x=X(t)\),
\[
 Y(t)=x+O(\log x),\qquad Y'(t)/X'(t)\to1,\qquad U(t)=x+o(1).
 \tag{9}
\]

\emph{Proof.} The first estimate follows from (4) and the bound for \(\log A'\). For the derivative the chain rule gives
\[
 \frac{Y'}{X'}=
 -\frac{\mathcal D\phi'(\mathcal D)}{\phi(\mathcal D)}
 \frac{\mathcal D'}{\mathcal D}\longrightarrow1.
\]

This proves the tail assertion. The key identity for the difference is
\[
 d(t-1)=|A(x)-A(x+\delta)|
       =|\delta| A'(x)(1+O(1/x)).
\]

Dividing by (4) and taking logarithms gives \(x+O(1/x)\). The constant \(c_a\) cancels upon replacing both defects by their \(\phi\)-values, with an additional \(o(1)\) in the logarithm.~\(\square\)

The last conclusion is stronger than one can deduce by differencing the first. For example \(Y_0(t)=X(t)\) satisfies that first estimate but \(Y_0(t)-Y_0(t-1)=x-\log(x+q)\). Even a zero error in approximating \(X\) would be the wrong property for this differencing argument. What matters is the common factor \(A'(x)\) in consecutive defects.

\subsection{5.2. An exact signed translation}\label{an-exact-signed-translation}

Set
\[
 T(t)=H^{-1}(H(t-1)+1).
\]

The ranges are right rays, so the inverse can be taken for large \(t\). Applying \(A\) to the desired identity and using (1) gives
\[
 X(T(t))=E_p(X(t-1))=X(t)+\delta.
 \tag{10}
\]

Use \(R=T\) if \(T(t)>t\) eventually and \(R=T^{-1}\) otherwise. Thus \(X(Rt)=X(t)+|\delta|\). Although \(R\) moves forward in both cases, it is \(T\) that preserves the orientation needed to read off \((p,q)\).

\textbf{Theorem~5.2} (\cite[Theorem~7]{15}). With \(Z(t)=\log_K U(t+1)\) the two limits in \(K\) are
\[
 \begin{aligned}
 \delta&=\lim_{t\to\infty}\big(U(T(t))-U(t)\big),\\
 q&=\frac{\lim_{t\to\infty}\exp_K(Z(t))
             [Z(T(t))-Z(t)-\delta]}{1-\exp_K(-\delta)},\\
 p&=q-\delta .
 \end{aligned}
 \tag{11}
\]

\emph{Proof.} Equation (9) at \(t\) and \(T(t)\) proves the first identity. At the next time \(U(t+1)=e^x-q+o(1)\), so the logarithm expansion at one yields
\[
 Z(t)=x-qe^{-x}+o(e^{-x}).
\]

Substituting \(x+\delta\) gives
\[
 Z(T(t))-Z(t)-\delta=q(1-e^{-\delta})e^{-x}+o(e^{-x}).
\]

Since \(\exp(Z(t)-x)\to1\) and \(\delta\ne0\), the formula follows. The input threshold in the limit formula is a time, while its tolerance is a positive element of \(K\).~\(\square\)

For \((p,q)=(2,0)\) the denominator is \(1-e^2<0\) and the second numerator tends to zero. For \((p,q)=(0,2)\) the first limit is two and the numerator tends to \(2(1-e^{-2})\). Replacing \(T\) by \(R\) without correcting orientation in the first example gives the wrong first limit. For \(p=q\) the defect vanishes identically and even (4) as a logarithmic assertion fails. Taking identical coordinates then gives an identity graph on a ray.

The first limit must be used as an exact element. An error \(\epsilon(t)\) introduced when subtracting \(\delta\) contributes \(-\epsilon(t)e^{Z(t)}\) to the numerator. Even \(e^{-x/2}\) is too large. These formulas concern identification with exact graphs and unlimited quantification. They supply no conditioning estimate for finite data.

\subsection{5.3. Integration as a transport problem}\label{integration-as-a-transport-problem}

Define a positive field function on a tail by
\[
 v(Y(t))=\lim_{h\downarrow0}\frac{Y(t+h)-Y(t)}{\phi(h)}.
\]

This formula is legitimate because numerator and denominator lie in \(K\). Numerically \(v(Y(t))=Y'(t)/c_a\).

\textbf{Proposition~5.3} (\cite[Theorem~6]{15}). For basic pairs, \(\mathsf M\) holds exactly when \(1/v\) has a definable primitive on a field tail in the induced structure.

\emph{Proof.} Under \(\mathsf M\), Proposition~1.2 converts \(Y^{-1}\) to a field-valued function. Multiply by the field parameter \(c_a\) to obtain the primitive. Conversely, for such a primitive \(J\), differentiation in external coordinates gives \((J\circ Y)'=c_a\). Thus \(J(Y(t))=c_a t+b\). Its unit increment supplies \(c_a\) inside \(K\). Subtract the value at a fixed late time \(t_0\) from the value at \(t_0+s\) and divide by that increment. The resulting map converts every \(s\ge0\) numerically into \(K\). Extend by oddness and apply Proposition~1.2.~\(\square\)

A primitive in a larger structure can change the answer. Speissegger's Pfaffian closure \cite{Sp} will provide one for a different coordinate in Section~11. That integration takes place over an o-minimal base, whereas the induced structure on \(K\) here can already see a discrete set of late \(Y(n)\).

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<6\baselineskip\newpage\fi
\section{6. Tests for ordinary multiplication}\label{tests-for-ordinary-multiplication}

\subsection{6.1. The dense ordering argument}\label{the-dense-ordering-argument}

An expansion of the ordered additive real group is called type A if it defines no set dense in an open interval carrying a definable order of type \(\omega\). This ordering may differ completely from the ambient ordering. We use the implication from \cite[Facts 1.1 and 1.3 in the preprint]{HT} that a field-type expansion outside type A defines every compact set in every finite dimension.

\textbf{Lemma~6.1} (\cite[Proposition~1.2]{11}). In the present basic setting a definable dense \(\omega\)-ordering implies both \(\mathsf M\) and definability of \(\mathbb Z\).

\emph{Proof.} Section~4 gives field type. Fix \(b\) large enough that \(f(x)=d(b+x)\) maps \([0,\infty)\) homeomorphically onto \((0,f(0)]\). By the quoted result the following externally described compact sets are definable.
\[
 \{0\}\cup f(\mathbb N_0),\qquad
 \overline{\{(f(x),f(y),f(xy)):x,y\ge0\}} .
\]

The first pulls back to the natural numbers. Intersect the second with \((0,f(0)]^3\) before pulling back. Relative closedness of the original product graph under the homeomorphism removes any ambiguity caused by taking closure. Signs give the full product.~\(\square\)

A frequent application starts with a definable set of field values dense in an interval, enumerated by tuples of nonnegative time integers. Restrict to a smaller bounded interval and translate it into the range of \(Y\). Pull back through \(Y^{-1}\). Ordering tuples by sum and then lexicographically gives finite initial segments. Retaining the first representation of each point produces the required ordering. This proves in particular that numerical integers in \(K\) suffice, by forming field rationals and pulling back their usual enumeration (using an order on the field integer tuples in that case). With the time integers already available, \(\mathsf M\) conversely gives the numerical integers by Proposition~1.2.

\subsection{6.2. Slow clocks}\label{slow-clocks}

Assume \(P\) nonconstant. A definable \(F(t)\to+\infty\) with \(F(t+1)-F(t)\to0\) is equivalent to \(\mathsf M\) \cite[Theorem~11]{13}. With multiplication take the positive square root. Conversely let \(a_n=F(n)\) at late time integers. For any \(0<u<v<1\) choose a late starting index after which every step has modulus less than \(v-u\). For every sufficiently large integer \(j\) take the first later index with \(a_n>j+u\). Its predecessor is at most \(j+u\), hence \(a_n<j+v\). The fractional parts are dense, and first occurrences order them as required by Lemma~6.1. No monotonicity or continuity of \(F\) is needed.

This proof explains why the limit must concern additive increments. The exponential sequence has successive increments increasing to infinity. Its logarithm has constant increments, and only the next logarithm has increments tending to zero. On the time side the very act of taking a logarithm would require justification.

\subsection{6.3. Blocks without monotonicity}\label{blocks-without-monotonicity}

For a definable sequence \(b_k\in K\) indexed by time integers \(k\ge N\), use blocks of positive gain \(g=b_n-b_m\) and define
\[
 h=\max_{m\le k<n}(b_{k+1}-b_k)_+,\qquad Q=h/g .
\]

Here \(x_+=\max(x,0)\). The integer interval is finite, so its maximum exists and is definable by order.

\textbf{Theorem~6.2} (\cite[Theorem~2.2]{31}). For nonconstant \(P\), \(\mathsf M\) is equivalent to existence of a single such sequence with \(\inf Q=0\) over positive-gain blocks.

\emph{Proof.} With numerical conversion use \(b_k=k\) in \(K\). For the reverse implication collect all normalized values
\[
 \frac{b_k-b_m}{b_n-b_m},\qquad m\le k\le n,\quad b_n>b_m.
 \tag{12}
\]

Given \(0<u<v<1\), choose a block with \(Q<v-u\). The first value above \(u\) in this block is at most \(u+Q<v\). Thus (12) is dense in the required interval and is enumerated by time integer triples. Apply Lemma~6.1.~\(\square\)

Telescoping yields \(Q\ge1/(n-m)\) even with losses. An arithmetic progression of positive step attains equality. For \(b_k=b^k\), \(b>1\), the last step gives \(Q=(1-b^{-1})/(1-b^{m-n})\). A long block alone is insufficient. Conversely, gains need not grow. For the external sequence \(b_k=1-1/k\) on \([m,2m]\) one has \(g=1/(2m)\) and \(Q=2/(m+1)\). Both the gain and the largest step vanish. This example is a test of the normalization, not an assertion of definability.

\subsection{6.4. From global growth to blocks}\label{from-global-growth-to-blocks}

A useful field version of the slow-clock test is \cite[Theorem~5]{15}. Under nonconstant drift, \(\mathsf M\) is equivalent to existence of a definable field function \(L(y)\to\infty\) such that, eventually,
\[
 L(\exp_K y)\le L(y)^C\qquad(C>1).
 \tag{13}
\]

Indeed (9) yields \(Y(t+1)<\exp_K^{\circ2}Y(t)\) and \(Y(t+2)>\exp_K Y(t)\) eventually. Under \(\mathsf M\) take the numerical version of \(Y^{-1}\), whose increase under one exponential is at most two. Conversely form \(\underline{L}(y)=\inf_{z\ge y}L(z)\) where \(L>1\). It tends monotonically to infinity and satisfies (13) by taking infima and using that the exponential maps a ray onto a ray. Then
\begingroup\postdisplaypenalty=10000
\[
 b_j=\log_K\log_K \underline{L}(Y(j))
\]\endgroup
is eventually nondecreasing and unbounded with steps at most \(2\log C\). Hold the left endpoint fixed and send the right endpoint to infinity in Theorem~6.2. This argument accounts for arbitrary oscillations of \(L\) before taking the lower envelope.

The more local tests of \cite[Sections~3--8]{31} address a different difficulty. A candidate may change speed over very short intervals, or leading terms may cancel. In the smooth setting of \cite[Theorem~8.6]{31} the samples considered there are finite lists of distinct triples
\[
 \log_K^{\circ k}Y(T^m(t+j)),\qquad m,j\in\mathbb Z,\quad k\ge0.
\]

That theorem proves algebraic independence of the germs and restrictions on growth of continuous nonconstant real branches algebraic over their field. We quote this result only to indicate its scope. Passing to an arbitrary definable function with quantifiers is a substantial extension beyond algebraic branches. Even for \(k=0\) the estimate \(Y(t)=X(t)+O(\log X(t))\) is too coarse to control subtraction at adjacent \(T\)-samples. The derivative estimate in (9) does show \(Y(Tt)-Y(t)\to\delta\), by integrating the derivative of \(Y\circ B\) over a fixed signed interval. It gives no leading equivalent for the centered difference.

\subsection{6.5. Dilations, invariance and widths}\label{dilations-invariance-and-widths}

Three further criteria place the uniformity requirement at different points. We give their scope to facilitate comparison with the negative theorem.

\textbf{Dilation families} (\cite[Corollary~5]{21}). Under the basic hypotheses with nonconstant drift put \(D_\rho=Y\circ(\rho\,\mathrm{id})\circ Y^{-1}\) on a field tail. Every fixed \(\rho\in\mathbb Q_{>0}\) is available by repeated addition and division by a fixed integer in time. A single definable family containing infinitely many distinct such germs is equivalent to \(\mathsf M\). In the difficult direction \cite[Theorem~2]{21} bounds the number of limiting slopes in a family in type A with the integers. Apply it after conjugating the family to time. Each indicated member then has increment limit \(\rho s\) for each real shift \(s\), continuously in \(s\). An infinite set of slopes forces failure of type A and Lemma~6.1 applies. The converse uses the whole family of positive time multipliers.

For one rational \(\lambda>1\), a differentiable time map commuting eventually with its dilation satisfies \(f'(\lambda t)=f'(t)\). This alone allows \(f(t)=t\,h(\log t/\log\lambda)\) with a positive differentiable periodic \(h\). The centralizer theorem in \cite{21} rules out the nonconstant choices for definable differentiable germs tending to infinity when multiplication fails. With two multiplicatively independent rational factors, continuity at one point on a common tail suffices there. The periodic example explains the regularity and definability issues that the bare functional equation leaves open.

\textbf{Invariant sets} (\cite[Corollary~2.3]{26}). For the analytic pairs considered there, \(\mathsf M\) is equivalent to existence of a definable set \(D\) with both colors unbounded above and \(t\in D\iff Rt\in D\) eventually. In \(x\) this is eventual periodicity of period \(|\delta|\). One cannot pull a periodic set back simply by writing \(X(t)\) in a formula. Section~12 proves the exclusion directly from (2), including in the enriched structure. This avoids the general dense and codense case in the original criterion.

\textbf{Width test} (\cite[Proposition~7]{28}). For analytic pairs put \(a=|\delta|\) and choose \(t_*\) so that \(a/2\le Y(Rs)-Y(s)\le2a\) for \(s\ge t_*\), justified by (9). For a jointly continuous definable family \(W:K^m\times[t_*,\infty)\to\mathbb R_{\mathrm{time}}\) ask for one \(\eta>0\) such that for arbitrarily large \(n\) there exist \(\xi,t\) with
\[
 \operatorname{diam} W_\xi([R^jt,R^{j+1}t])\ge\eta
 \qquad(0\le j<n).
\]

This existence is equivalent to \(\mathsf M\) in \cite{28}. Under multiplication choose a single large multiplier for the shortest of the finitely many intervals. For the reverse direction \cite{28} uses a common level of a periodic observation after a fixed integer dilation of the output. Each interval then covers a period. The subsequent uniform oscillation argument is a separate input. Choosing a new \(\xi\) at every step would not supply repeated crossings for a single function.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<6\baselineskip\newpage\fi
\section{7. The analytic input to the negative theorem}\label{the-analytic-input-to-the-negative-theorem}

\subsection{7.1. Bounded shifts and a conjugacy}\label{bounded-shifts-and-a-conjugacy}

From now through Section~12 assume the analytic hypotheses. For a large \(w_0\) write
\[
 \Phi(w,u)=X(B(w)+u),\qquad w\ge w_0,\quad 0\le u\le1.
\]

The endpoints are \(w\) and \(E(w)\). A fixed bounded interval of shifts is obtained from finitely many compositions and inversions on a later ray. In contrast, the full family with variable unbounded \(u\) would recover \(X\) on a tail by fixing \(w\). Its growth exceeds every fixed exponential iterate. Indeed \(X(t+2)>\exp X(t)\) eventually, and \(X'(t)\to\infty\) gives \(X(t-2j)>t\) eventually for each fixed \(j\).

Call an expansion of the real exponential field \textbf{exponentially bounded} if, given any unary definable \(f\) on a tail, there is a finite \(j\) with \(|f(t)|\le\exp^{\circ j}(t)\) for all sufficiently large \(t\). The integer \(j\) can depend on the function.

\textbf{Analytic input 7.1} (\cite[Theorem~3.1]{29}, \cite[Theorem~3.1]{30}). There is an exponentially bounded o-minimal expansion \(\mathcal S\) of the real field containing the exponential, restricted analytic functions, \(\Phi\) and the late conjugacy \(g\) of (6). On a sufficiently late ray \(g=\mathrm{id}+\kappa\) is smooth with positive derivative and
\[
 \kappa(x)=\log(1+e^{-x}(-\delta+\kappa(E x))),
 \qquad \kappa^{(j)}(x)=O_j(e^{-x/4})\quad(j\ge0).
 \tag{14}
\]

We take the regular-system and quasianalytic results underlying this input from \cite{28,29,30}. The rest of this section explains the proof mechanism and checks the deductions from the regular-system bound. Sections~8--10 use only the stated input. In particular the reader may proceed directly to Section~8 without using the nonstandard terminology below.

To check compatibility of the two constructions of \(g\), rearrange (6) to get (14). In the class of conjugacies with bounded displacement the solution is unique on a tail. For two such solutions the difference at \(x\) is bounded by \(2e^{-x}\) times the difference at \(E x\), by the mean value theorem for the logarithm. Iterate where the factor is below \(1/2\). This identifies the inverse-branch solution of \cite{28,30} with Lemma~3.3. It also gives \(\kappa(x)\sim-\delta e^{-x}\). The sign is opposite to the translation (10) because here the map conjugates \(E_q\) to \(E_p\).

\subsection{7.2. Why a quasianalytic class appears}\label{why-a-quasianalytic-class-appears}

The identity \(A(g(X(t)))=\alpha(t)\) shows that compact restrictions of the limiting lift must be accommodated. By Theorem~3.4 they have no analytic germ. Smoothness alone is too weak for uniform level counting. On \([0,1]\) the functions \(e^{-n^2}\sin(2\pi n u)\) converge to zero in every fixed derivative order and have \(2n+1\) zeros. This example concerns smooth convergence alone. Whether a given sequence is realizable by transition profiles is a separate constraint.

A Denjoy--Carleman estimate controls all orders by bounds of the form \(C^{j+1}M_j\) on compact sets. Quasianalyticity means that a zero infinite jet forces local vanishing in the class. In \cite[Theorem~1]{28} the weight is common across analytic pairs, with constants and starting indices allowed to depend on the pair. The restricted quasianalytic structures of Rolin, Speissegger and Wilkie \cite{RSW} provide a polynomially bounded setting for the compact data used in \cite{30}. For the application one needs the closure and growth properties of the chosen class. A statement merely that a given function has no flat point would not provide them.

The finite-sum theorem \cite[Theorem~3]{28} bounds, for fixed \(m\), the number of solutions on any sufficiently late unit interval of
\[
 \sum_{i=1}^m c_i D(s+u_i)=b,
 \qquad u_i\ge0\text{ distinct},\quad c_i\ne0.
\]

The threshold and bound are independent of the coefficients, level and spacings. Here cancellation may occur even for fixed separated shifts. For \(u_2=u_1+1\) the phases cancel in a difference and only the signed defect remains. Its monotonicity proves a one-solution bound in this special case. For coalescing shifts dividing by their separation suggests a derivative, but a zero limit could erase all information about level counts. The proof in \cite{28} uses differential elimination of residual terms in addition to control of the normalized phases. We quote that stronger result for comparison. The projection argument below does not assume a level bound for a formula obtained by arbitrary real quantification.

\subsection{7.3. What the finite jet detects}\label{what-the-finite-jet-detects}

We illustrate the nondegeneracy calculation of \cite[Lemma~2.3]{30}. It explains why the passage from the one-coordinate result \cite{29} to a language containing \(g\) needs another argument. For fixed \(d\) put \(x_j=E^{\circ j}(x)\), \(e_j^*=e^{-x_j}\), and temporarily regard \(e_0,\ldots,e_d\) as independent variables. Let \(F_j\) be the nesting of \(\log(1+e_i(-\delta+z))\) from \(i=j\) down to \(0\), starting at \(z=0\). Put \(F_{-1}=0\) and
\[
 \nu_j=(e_0\cdots e_{j-1})^{-1},\qquad
 \mathcal L=-\sum_{i=0}^d\nu_i e_i\partial_i.
\]

The empty product is one. Along the actual curve \(x_j'=\nu_j\), so \(\mathcal L\) implements differentiation. The difference \(F_j-F_{j-1}\) vanishes on every coordinate hyperplane \(e_i=0\), \(i\le j\), and its first product coefficient is \(-\delta\). Factoring its analytic series and differentiating gives
\[
 \mathcal L^r(F_j-F_{j-1})=e_j\nu_j^{r-1}h_{jr},
 \qquad h_{jr}(0)=(-1)^r(-\delta).
\]

Indeed set \(b_j=\sum_{i<j}\nu_i/\nu_j\) and \(L_j=-\sum_{i\le j}(\nu_i/\nu_j)e_i\partial_i\). All ratios used here extend as monomials. Since \(\mathcal L\nu_j=\nu_j^2 b_j\), the recurrence is
\[
 h_{j,r+1}=L_j h_{jr}+((r-1)b_j-1)h_{jr}.
\]

At zero \(b_j=0\) and the differential term vanishes. For \(j>i\) the ratio of the \(j\)-th prefactor to the \(i\)-th is
\[
 \exp\left(-x_j+x_i+(r-1)\sum_{l=i}^{j-1}x_l\right)\to0.
\]

Apply \(e_i\partial_i\) before comparing. Earlier terms do not depend on \(e_i\), the \(i\)-th term retains its leading coefficient, and later terms have bounded analytic factors after removal of their prefactors. Consequently, for \(\Theta_r=\mathcal L^r F_d\) with \(0\le r\le d\) and \(0\le i\le d\),
\[
 \partial_i\Theta_r(e^*)=(-1)^r(-\delta)\nu_i^{r-1}(1+o(1)).
\]

After multiplying column \(i\) by \(\nu_i\), the largest determinant term pairs increasing row indices with increasing column indices. Swapping an inversion increases the modulus by a factor tending to infinity, since \(\nu_{i+1}/\nu_i=e^{x_i}\). Undoing the column factors gives
\[
 \det D\Theta(e^*)\sim
 (-1)^{d(d+1)/2}(-\delta)^{d+1}\prod_{i=0}^d\nu_i^{i-1}.
 \tag{15}
\]

For \(d=0\) the derivative tends to \(-\delta\). For \(d=1\) the determinant tends to \(-\delta^2\) even though \(e_1^*\) is far smaller than any power of \(e_0^*\). These cases help distinguish a small input from a singular inverse problem.

Replacing the terminal zero by \(\kappa(x_{d+1})\) gives the exact nesting. For fixed derivative orders the chain rule costs at most powers of \(1/e_d^*\), since derivatives of \(x_j\) are polynomials in the earlier exponentials. Equation (14) leaves an error smaller than every fixed power of \(e_d^*\). To use (15) with approximate jets one also needs quantitative inversion and definable selection of isolated solutions. Those steps and the simultaneous treatment of several centers are part of \cite[Section~2]{30}. The determinant alone proves neither o-minimality nor a uniform statement for clustered inputs.

\subsection{7.4. From regular zeros to growth bounds}\label{from-regular-zeros-to-growth-bounds}

Here is the precise role of the dimension count. Work in a nonprincipal ultrapower of the reals with the standard functions extended. Two positive infinite sizes are in the same class if each is bounded by a standard iterate of \(E\) of the other. This is equivalent to bounded difference in \(B\)-time by (1). Count the classes among infinite coordinate magnitudes and reciprocals of nonzero magnitudes. The regular-system theorem \cite[Theorem~2.1]{30} bounds this count by \(k\) at any common zero of \(N-k\) functions of its smooth system in \(N\) variables with independent differentials.

The system is the differentiated algebra of totalized functions described in \cite[Section~2]{30}, including exponential and compact quasianalytic data, bounded shifts and conjugacy derivatives, with division by nowhere-zero functions. Global \(B\) is absent. For example
\[
 \partial_u\Phi(w,u)=1/B'(\Phi(w,u)),\qquad
 \partial_w\Phi(w,u)=B'(w)/B'(\Phi(w,u)).
\]

The right derivative at zero recovers \(B'\) by reciprocation. This closure explains why a primitive is more costly than a derivative. The rank argument adapts the interpolation method of \cite[Sections~4--5]{CKP}. Over the polynomially bounded base one bounds the dimension of the rational span of logarithmic values modulo bounded elements by the number of free variables. Hermite interpolation replaces jets while preserving the independent rows. The logarithmic scales of the \(B\)-jets and forward scales of (15) supply the lower bound. Independence and separation of the centers, especially when shifted arguments are close, are substantive inputs of \cite{29,30}.

For a fixed system and a fixed choice of \(k+1\) candidate sizes the count implies a finite \(M\) excluding
\[
 s_1>M,\qquad s_{i+1}>E^{\circ M}(s_i).
 \tag{16}
\]

Otherwise take witnesses with \(M\to\infty\). Their ultrapower gives \(k+1\) inequivalent infinite sizes because iteration is increasing and expansive on the chosen ray. For a square system after subtracting any fixed target, regular preimages are bounded by the case \(k=0\). Infinitely many distinct ones would have an accumulation point. Translate this point to zero and take a subsequence with one fixed coordinate nonzero and tending to zero. Its reciprocal contradicts the translated bound. This proves \(0\)-regularity, which asks for finiteness of the regular points separately for each fixed square map and target. The uniformity enters next. With geometricity and differential closure as checked in \cite{30}, Lion's theorem \cite[Fact 7.1]{CKP} bounds the number of connected components of all fibers of each fixed map uniformly in the target. The proof of \cite[Theorem~7.3]{CKP} uses this result to obtain the affine-section bounds needed by Wilkie's criterion \cite[Fact 7.2]{CKP}. Thus the conclusion is o-minimality without a separate assumption of uniform regular-fiber cardinality.

For exponential boundedness a further step is essential. We detail the quantifiers in the upper approximation result of Berarducci and Servi \cite[Definitions 6.3--6.6 and Theorem~6.11]{BS} as applied in \cite{29,30}. The closed zero sets form the relevant W-structure. Products and sums of squares implement unions and intersections, affine pullbacks implement sections, and o-minimality bounds the numbers of components in families of affine sections. Graphs of the smooth witnesses are themselves zero sets. The complement and closure results of \cite{BS} then place the definable graphs in the required closure.

Take the graph \(Z\) of the absolute value of a continuous definable unary function on a closed late ray. It is closed and equals its boundary. In the form used here there are \(\ell\ge1\) and finitely many smooth maps \(F_j:\mathbb R^{\ell+1}\to\mathbb R^\ell\) from the system. For successively sufficiently small positive \(\rho,\epsilon_1,\ldots,\epsilon_\ell\), each \(a\in Z\) of norm at most \(1/\rho\) admits \(j\), \(b\in\mathbb R^2\) and \textbf{some} \(u\in\mathbb R^{\ell-1}\) with
\[
 \|b-a\|<\rho,\qquad F_j(b,u)=\epsilon .
\]

These auxiliary variables are existential, and the smallness thresholds may depend on earlier perturbations. Treat \(\epsilon\) as variables. There are \(2\ell+1\) variables and \(\ell\) independent rows because the perturbation block is \(-I_\ell\). Thus \(k=\ell+1\), whereas the selected list
\begingroup\postdisplaypenalty=10000
\[
 |b_1|,\ |b_2|,\ 1/\epsilon_1,\ldots,1/\epsilon_\ell
\]\endgroup
has length \(\ell+2\). Choose a common \(M\) in (16) for the finite list of systems. If \(a=(t,y)\) has \(t>M+1\) and \(y>1+E^{\circ M}(t+1)\), choose \(\rho<1\) sufficiently small to include \(a\). Next choose \(1/\epsilon_1>E^{\circ M}(y+1)\), and each subsequent reciprocal above the same iterate of its predecessor, meeting the successive smallness requirements. The approximating solution violates (16). This proves a fixed iterate bound, since \(E(x)\le\exp^{\circ2}(x)\) eventually and a further iterate absorbs the unit shifts. Eventual continuity completes the argument for arbitrary unary functions.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<6\baselineskip\newpage\fi
\section{8. The rank of an iteration sample}\label{the-rank-of-an-iteration-sample}

\subsection{8.1. Three sparsity statements}\label{three-sparsity-statements}

For a set \(\Omega\) in an expansion of the real field, call it sparse if every total base-definable scalar function of any finite positive arity sends the corresponding power of \(\Omega\) to a nowhere dense set. The adjective refers to the base structure. In a richer language even a single additional function could change this condition.

Friedman and Miller \cite{FM} study expansions by sparse sets. Their fast-sequence theorem \cite{Fast} treats sequences for which every base-definable unary function grows negligibly compared with the next term. This latter assumption fails for an orbit with definable successor \(\sigma\) because \(\sigma(w_i)/w_{i+1}=1\). Miller and Tyne \cite{MT} address iteration sequences whose iterates dominate definable growth. Their result and sparse-set preservation give the qualitative background. The extra information in \cite[Theorem~4.1]{29} is an optimal rank by arity and a proof tracing the effect of projection. We supply the argument because it allows a quantitative reading of the transition bound.

There is also a finite-rank result in an additive language. Fujita \cite{Fj} considers expanding the ordered real group or the ordered real vector space by a countable set and a compact set of finite Cantor--Bendixson rank, assuming local o-minimality after adjoining the countable set alone. In (17) below, finite rank is a conclusion about every sampled image in a field expansion. The orbit itself is unbounded.

\textbf{Theorem~8.1} (\cite{29}). Let \(\mathcal S\) be exponentially bounded and o-minimal over the real exponential field. Suppose \(\sigma\) is definable and increasing on an invariant ray with \(\sigma^{\circ2}(t)>\exp(t)\) eventually. Take \(w_0\) in this invariant ray and suppose the sequence defined by \(w_{i+1}=\sigma(w_i)\) increases strictly to infinity. Put \(\Omega=\{w_i:i\ge0\}\). For any total base-definable \(F:\mathbb R^d\to\mathbb R\),
\[
 \left(\overline{F(\Omega^d)}\right)^{(d+1)}=\varnothing.
 \tag{17}
\]

The exponent is best possible for each \(d\ge1\).

\subsection{8.2. A bound uniform over prefixes}\label{a-bound-uniform-over-prefixes}

Discard finitely many initial terms so that \(w_0>1\), \(\sigma(t)>t\) and the iterate comparison holds on the ray. Indeed if \(\sigma(t)\le t\) there, monotonicity would give \(\sigma^{\circ2}(t)\le t\). Discarded arguments can later be fixed as parameters in lower arities. Finite unions commute with each finite derivative.

For a total definable \(G(u,t)\) we claim there exist one \(j\) and a definable \(T(u)\) such that
\[
 |G(u,t)|\le\sigma^{\circ j}(t)\quad\text{if }t>T(u).
 \tag{18}
\]

Apply cell decomposition to obtain finitely many parameter cells \(C\) on each of which \(G\) is continuous above a continuous graph \(a(u)\), using a constant if the final cell is the whole line in the last coordinate. For \(t>1\) exhaust \(C\) by the compact subsets
\[
 C_t=\{u\in C:\|u\|\le t,\ a(u)\le t-1,\
        \operatorname{dist}(u,\overline C\setminus C)\ge1/t\}.
\]

Omit the distance test if the frontier is empty. Local closedness makes the frontier closed and excludes limits outside \(C\). The maximum of \(|G(u,t)|\) on \(C_t\), taken as zero on empty fibers, is a definable unary function. Bound these finitely many maxima by a common iterate using exponential boundedness. For each \(u\) choose a definable threshold above which \(u\in C_t\) and the bound holds, for example one plus the infimum of sufficient positive thresholds. This proves (18).

It follows by induction that there is \(N_F\) such that for sorted indices
\[
 |F(w_{i_1},\ldots,w_{i_d})|\le w_{i_d+N_F},
 \qquad i_1\le\cdots\le i_d.
 \tag{19}
\]

The unary case absorbs a finite prefix by increasing \(N_F\). Bound \(T\) on the first \(d-1\) entries by induction. If the last gap exceeds \(N_T\), (18) applies. For the finitely many smaller gaps \(h\), substitute \(\sigma^{\circ h}\) of the penultimate input for the last and apply the lower-arity statement. Extend partial operations arbitrarily but definably off their needed domains. Taking the maximum of the resulting bounds proves (19).

\subsection{8.3. Compactifying the gaps}\label{compactifying-the-gaps}

Compose \(F\) with \(z\mapsto z/\sqrt{1+z^2}\) so its values are bounded. On sorted tuples use gap coordinates \(h_1=i_1\), \(h_j=i_j-i_{j-1}\) for \(j>1\). The samples now extend continuously to
\begingroup\postdisplaypenalty=10000
\[
 K_d=(\mathbb N_0\cup\{\infty\})^d
\]\endgroup
with the one-point compactification topology on each factor. We prove this by induction. For a boundary point take the last coordinate \(m\) equal to infinity. Along finite tuples tending to that point all later gaps are eventually fixed. Their arguments are fixed iterates of \(w_{i_m}\). Collapse them to give a bounded definable function \(G(u,t)\) on the prefix and \(t=w_{i_m}\).

O-minimality gives \(G_\infty(u)=\lim_{t\to\infty}G(u,t)\), definable by the limit formula. For any fixed tolerance apply (19) to the definable threshold for convergence. When \(m>1\), a sufficiently large gap \(h_m\) puts \(t\) beyond this threshold for every sampled prefix at once. For \(m=1\) ordinary convergence suffices. The remaining samples of \(G_\infty\) have a unique limit by induction, with the empty prefix a constant. Thus the closure of the graph in \(K_d\times[-1,1]\) has one value over each point. Compactness makes the projection onto \(K_d\) a homeomorphism, proving continuity.

The \(j\)-th derivative of \(K_d\) consists of points with at least \(j\) infinite coordinates. Indeed a point with exactly \(j\) such coordinates is isolated in that layer and all higher layers together by fixing its finite coordinates. One with more can be approached by making one infinite coordinate finite. For a continuous map on a compact metric space any sequence of distinct image points converging to a limit has a subsequence of preimages converging to a nonisolated point. Iterating on the closed derivatives proves that the image has empty \((d+1)\)-st derivative. Restrict to \((-1,1)\) and undo the homeomorphism. Taking the finite union over permutations gives (17).

For sharpness take \(F(z)=\sum_{i=1}^d(1+z_i^2)^{-1}\). Write \(c_j=(1+w_j^2)^{-1}\) on a positive tail. In the \(r\)-th derivative of the closure lie all sums of \(d-r\) such terms, by induction using \(s+c_j\to s\) through distinct values. At \(r=d\) this includes zero. This finishes the proof of Theorem~8.1.~\(\square\)

For two arguments the gaps distinguish the cases of fixed first index and diverging second, simultaneous escape at fixed difference, and simultaneous escape with diverging difference. Compactifying the two raw indices would combine the last two cases. The function \(F(x,y)=x/y\) on positive inputs already distinguishes the diagonal from a successor pair for \(\sigma=E_q\). This is why the difference coordinates enter the proof.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<6\baselineskip\newpage\fi
\section{9. Projections and unary boundaries}\label{projections-and-unary-boundaries}

\subsection{9.1. A representation by indexed tests}\label{a-representation-by-indexed-tests}

Let \(\mathcal S^\sharp\) expand the base of Theorem~8.1 by every relation on every finite power of \(\Omega\). The image bound concerns base functions. A general formula in \(\mathcal S^\sharp\) may alternate quantifiers over all reals and tests on the orbit. It would be circular to apply (17) directly to a function definable in this larger structure.

\textbf{Theorem~9.1} (\cite[Theorem~4.1]{29}). Every unary family in \(\mathcal S^\sharp\) has a uniform finite bound on the derived length of its boundaries.

\emph{Proof.} We represent membership of a tuple \(x\) by the truth array
\begingroup\postdisplaypenalty=10000
\[
 \big( \mathbf 1_{X_j(u,x)}:1\le j\le J,\ u\in\Omega^{m_j}\big)
 \tag{20}
\]\endgroup
for finitely many base-definable test types \(X_j\). Membership is given by some fixed Boolean function of the entire array. This function need not have a first-order definition. The assertion is only that equal arrays give equal decisions. Allow \(m_j=0\) for ordinary tests. An added predicate applied to terms can be tested by recording equality with every sample tuple and accepting equality at an index in the specified relation. Complement and finite Boolean combinations preserve this representation.

Consider projection in one real variable \(t\). For each test \(X_j(u,x,t)\), cell decomposition in \(t\) expresses its truth by parameter conditions and signs of \(t-f_i(u,x)\) with finitely many endpoint types. Extend endpoints by zero outside their domains, keeping domain tests. We must know which assignments of signs to \emph{all} endpoints admit a common real \(t\). It suffices to determine the same collection of realizable assignments whenever two new arrays are equal.

If an equality occurs, pairwise comparisons with that endpoint decide consistency. Otherwise collect all strict lower endpoints in \(L\) and strict upper endpoints in \(U\). If both are nonempty, require \(l<u\) for all pairs. This ensures finite \(a=\sup L\le b=\inf U\). The required point exists if \(a<b\), or if \(a=b\) and neither side attains the common value. The latter nonattainment condition can be tested by absence of a maximum and a minimum. A strictly positive gap is equivalent to
\[
 \exists l\in L,\ u\in U\quad
 \forall l'\in L,\ u'\in U\quad u-l<2(u'-l').
 \tag{21}
\]

Indeed the infimum of the positive differences is \(b-a\). If it is positive, choose one difference below twice the infimum. If it is zero, every proposed difference fails against some smaller one. When only \(L\) is nonempty, boundedness above is equivalent to some \(l\in L\) satisfying \(l'<l+1\) for all \(l'\in L\). Use the reflected rule for \(U\) alone. Empty constraints always have a solution.

All these tests require at most four endpoint tuples simultaneously. Their index quantifiers are part of the Boolean decision about the array. Thus the new array uses finitely many types of base comparisons and determines realizability of all the old sign assignments. Accept if some realizable assignment passes the old Boolean rule. This proves closure under projection, and by induction covers all formulas.

For a unary family now decompose these final base tests in the free real variable, treating the family parameter \(a\) as an additional argument. Outside the finite union
\begingroup\postdisplaypenalty=10000
\[
 C_a=\bigcup_i\overline{f_i(\Omega^{m_i},a)}
\]\endgroup
there is an open interval around the point avoiding every endpoint for every index. The whole array is constant there. Thus \(\partial D_a\subseteq C_a\). Theorem~8.1 gives the common bound \(1+\max_i m_i\) when there are endpoints, and the empty list gives empty boundary.~\(\square\)

A pairwise order check alone would accept the lower set \(\{0\}\) and upper set \(\{1/n:n\ge1\}\) for strict inequalities. No positive real lies below all the upper endpoints. Conversely the lower and upper sets \(\{-1/n\}\) and \(\{1/n\}\), with \(n\) running through the positive integers, have zero gap but admit zero. These external examples explain the need for both clauses in the projection proof.

\textbf{Comparison with uniformity over fields.} Farris and Hieronymi \cite{FH} show that in an expansion of the real field where each definable unary set has interior or is a finite union of discrete sets, the number of discrete sets needed for empty-interior fibers is bounded uniformly in a definable family. This applies on the \(\mathcal S^\sharp\) side once the qualitative property is established. Our proof gives a bound from the numbers of orbit entries, and the translation in Section~10 then applies to the ordered additive group. Applying the field theorem directly to \(\mathcal M^\natural\) would require the very time product being excluded. The interpreted field does not change that hypothesis.

\subsection{9.2. A coarse syntactic bound}\label{a-coarse-syntactic-bound}

Applied to the array (20), the proof gives a bound that is useful even without effective cell decomposition. Suppose the initial array uses at most \(m\) orbit entries per test and there are \(s\) successive real projections in a prenex presentation. Taking complements costs nothing, and decomposition of one base test introduces no orbit entries. Each comparison in (21) uses at most four old tuples. Inductively the final array therefore uses at most \(4^s m\) entries per test. Consequently
\[
 (\partial D_a)^{(1+4^s m)}=\varnothing .
 \tag{22}
\]

The estimate applies to the specified representation. Base quantifiers already absorbed into a test do not count as projections. Extra variables introduced to express graphs in a relational language do count if they are projected after orbit relations have entered. The proof permits an arbitrary Boolean rule, so it does not give an algorithm for deciding it. Nor does sharpness of (17) imply sharpness of (22).

For example \(\exists t\,X(u,t,x)\) with a single fixed sample \(u\) is still a base test in \((u,x)\). In contrast, asking for one \(t\) satisfying all the inequalities determined by a set of samples uses a simultaneous cut. The latter problem is the one responsible for the factor four. Which representations can avoid that cost is a more specific question than effective o-minimality of the base.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<6\baselineskip\newpage\fi
\section{10. Returning from the orbit to time}\label{returning-from-the-orbit-to-time}

\subsection{10.1. Two interpolation problems}\label{two-interpolation-problems}

Choose a large integer \(n_0\), set \(w_k=X(n_0+k)\), and let \(\Omega\) be their range. This is an orbit of \(E\) with \(E^{\circ2}>\exp\) eventually. The analytic input and Theorem~9.1 apply. The first interpolation in \cite[Section~5]{27} is
\[
 \Psi_B(w,z)=X(B(w)+B(z)-n_0).
\]

Take \(z\) on a compact neighborhood of \([w_0,w_1]\) in the analytic domain. Then \(B(z)-n_0\) varies in a fixed compact interval, so bounded shifts define \(\Psi_B\) on a sufficiently late ray, adjusting the compact start by analytic restrictions. At \(w=w_k\) its value is \(E^{\circ k}(z)\) by (1). Theorem~8.1 proves sparsity also in the reduct generated by this interpolant over the restricted analytic exponential field. This is the standard interpolation result of \cite[Theorem~5.1]{29}.

The second problem asks for a bounded single family \(G\) giving the transition on an entire unit interval at each orbit point. The preceding formula returns a large spatial value. Composing it with \(A\) on an unbounded domain would invoke an unavailable coordinate. The conjugacy moves the evaluation of \(A\) back into a compact interval.

\textbf{Lemma~10.1} (\cite[Lemma~4.1]{30}). For a sufficiently late choice of \(n_0\) there is a bounded \(\mathcal S\)-definable \(G\) with
\[
 G(\theta,w_k)=H(n_0+k+\theta)-n_0-k
 \qquad(0\le\theta<1).
 \tag{23}
\]

\emph{Proof.} For \(w\ge w_0\) write \(y=\Phi(w,\theta)\) and \(v=g^{-1}(y)\). Increase \(n_0\) so all arguments lie on the required rays, allowing one backward unit. Since \(g^{-1}(y)-y\to0\) and \(B'\) is bounded, \(|B(v)-B(y)|<1/2\). Read this difference \(s\) without evaluating either coordinate separately. Solve \(\Phi(y,s)=v\) for \(0\le s<1\) if \(v\ge y\), and \(\Phi(v,-s)=y\) for \(-1<s<0\) otherwise.

Put \(z=X(n_0+\theta+s)\) and \(G(\theta,w)=A(g(z))-n_0\). Only \(X\) on \([n_0-1,n_0+2]\) and \(A\) on a compact subset of its open ray are used. They are restricted analytic there, and \(g\) belongs to the base. The output is bounded. At \(w=w_k\) we have \(B(v)=B(z)+k\), so \(v=E^{\circ k}(z)\). Conjugating gives \(E_p^{\circ k}(g(z))=y\). Apply \(A\) and use \(y=X(n_0+k+\theta)\) to obtain (23).~\(\square\)

\subsection{10.2. A code with one carry}\label{a-code-with-one-carry}

Represent an integer \(j\) by \(c_j=w_j\) for \(j\ge0\) and \(c_j=-w_{-j}\) for \(j<0\), choosing \(w_0>0\). The negative code \(-w_0\) is excluded. Every relation on finite tuples of these codes is definable in \(\mathcal S^\sharp\) by splitting the signs. Represent a time \(j+\theta\) by \((c_j,\theta)\), \(0\le\theta<1\). This is an external bijection with a definable domain. No definable real function \(w_j\mapsto j\) is required.

Order is lexicographic with the coded integer order. If two fractional parts sum to \(r\), use integer sum and fraction \(r\) for \(r<1\), and increase that integer sum by one and use \(r-1\) otherwise. A named integer relation requires all fractional parts to be zero. For the transition at \(j=n_0+k\), access \(w_k\) by an integer relation on codes and write
\[
 H(j+\theta)=j+G(\theta,w_k).
\]

Only finitely many integers \(l\) can satisfy \(0\le G-l<1\) because \(G\) is bounded. Use \((c_{j+l},G-l)\) in that case. The finite choice allows negative carries and counts an exact integer output with fractional part zero.

The remaining graph is the bounded parametrized curve \((B(x),A(x))\), \(c<x<X(n_0)\). Both functions extend analytically past the compact endpoints. This step does not assume that the inverse \(X\) extends analytically at \(B(c)\). A bounded graph can be coded by splitting each coordinate into finitely many integer slices and translating by fixed integers. The same argument covers restricted analytic graphs on boxes, with the zero value outside handled by a separate condition.

\textbf{Theorem~10.2} (\cite[Theorem~1.1]{30}). The analytic pair satisfies (2) for all families in \(\mathcal M^\natural\).

\emph{Proof.} Replace each quantified time by a pair ranging over the code domain. The preceding graph definitions translate every formula including its parameters. For a given unary family all sections
\begingroup\postdisplaypenalty=10000
\[
 D_{a,j}=\{\theta\in[0,1):j+\theta\in D_a\}
\]\endgroup
are thus one \(\mathcal S^\sharp\)-definable family with varying parameter codes and integer code. Theorem~9.1 gives a common \(r\) killing the boundaries of these sections. On each open cell \((j,j+1)\) the boundary agrees with the translate of the section boundary. Taking accumulation points is local on open sets, so the agreement persists for every finite derivative. Hence \((\partial D_a)^{(r)}\subseteq\mathbb Z\). One more derivative removes all remaining points.~\(\square\)

For \(F=\partial D_a\) with \(F^{(r)}=\varnothing\), split \(F\) into \(F^{(i)}\setminus F^{(i+1)}\) for \(0\le i<r\). Each consists of isolated points in a closed set and is discrete. Intersect these layers with \(D_a\) and add its interior. This gives d-minimality with a uniform bound. Together with the rational-set contradiction of Section~1 it completes Survey theorem 1.1.

The extra derivative accounts for a real feature of the coding. For \(D=\mathbb Z\) every open cell has empty trace, whereas its global boundary is nonempty. Conversely, counting cell boundaries separately with bounds that grow with \(j\) would not prove (2). The single interpolant in (23) is responsible for uniformity over the cells.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<6\baselineskip\newpage\fi
\section{11. Two groups and the rigidity of interpolation}\label{two-groups-and-the-rigidity-of-interpolation}

\subsection{11.1. Equality of differences}\label{equality-of-differences}

Miller and Starchenko \cite{MS,TG} ask about definable isomorphisms between ordered group structures in an o-minimal setting. Here we consider their real-line case. Equality of differences provides an unusually weak description of the second group. Let \(b(w)=B(w)-n_0\) on \([w_0,\infty)\) and name
\begingroup\postdisplaypenalty=10000
\[
 Q(w,x,y,z)\quad\Longleftrightarrow\quad b(w)-b(x)=b(y)-b(z)
\]\endgroup
on that ray, false otherwise. Let \(\mathcal R_b=(\mathbb R_{\exp},Q)\) where \(\mathbb R_{\exp}\) includes the field operations.

\textbf{Theorem~11.1} (\cite{27,29}, in particular \cite[Theorem~5.3]{29}). This structure is o-minimal and defines a continuous ordered group on \(\mathbb R\) with no definable isomorphism to addition, even with parameters.

\emph{Proof.} For this proof take \(\mathcal S\) to be the one-coordinate base of \cite[Theorem~3.1]{29} with bounded shifts \(\Phi\) for \(B\), and \(\mathcal S^\sharp\) its orbit expansion. The conjugacy \(g\) and the coordinate \(A\) are unnecessary. First place \(Q\) inside an o-minimal expansion. From \(\Phi\) recover \(B'\) as in Section~7. The Pfaffian closure of the o-minimal base is o-minimal by \cite{Sp} and defines a primitive on the ray. In this application the graph is a connected integral curve of \(dy-B'(x)dx=0\) and the Rolle property follows by applying Rolle's theorem to \(y-B(x)\) along paths. Fixing a constant recovers \(B\) and hence \(Q\). Passing to the reduct gives o-minimality of \(\mathcal R_b\).

Next place \(Q\) in a \emph{different} expansion, \(\mathcal S^\sharp\). Every \(w\) in the ray is uniquely \(\Phi(w_i,u)\) with \(0\le u<1\) since the intervals \([w_i,w_{i+1})\) partition the ray. Thus \(b(w)=i+u\) externally. With four such representations the integer expression \(i-j-k+l\) must equal the negative of the fractional expression \(u-v-r+s\). The latter is strictly between \(-2\) and \(2\), so there are just three integer cases. Each is an available orbit predicate. If \(\mathcal R_b\) defined \(b\), then \(\mathcal S^\sharp\) would define \(b(\Omega)=\mathbb N_0\), and field division would contradict Theorem~9.1.

Finally define externally
\[
 \vartheta(t)=\operatorname{sgn}(t)b(w_0+|t|),\qquad
 t\oplus s=\vartheta^{-1}(\vartheta(t)+\vartheta(s)).
\]

The homeomorphism gives a continuous ordered group. Its graph is definable because \(w_0\) is the minimum of the diagonal of \(Q\) and \(b(a)+b(c)=b(d)\) means \(Q(d,a,c,w_0)\). Moving negative terms across equality reduces all sign cases to this relation or its permutations, with the all-zero case immediate. Any definable isomorphism \(f\) to addition is continuous on some interval by o-minimality and everywhere by group translations. Then \(f\circ\vartheta^{-1}\) is continuous additive, hence a nonzero scalar multiple of the identity. Dividing \(f(w-w_0)\) by that scalar defines \(b(w)\), a contradiction.~\(\square\)

This example attains the upper bound behind the name ``two-group question.'' By Miller and Starchenko \cite{MS} (see \cite[p.~1]{TG}), an o-minimal expansion of the real line supports at most two continuous definable group laws on the line up to definable group isomorphism. Theorem~11.1 separates the classes of \((\mathbb R,+)\) and \((\mathbb R,\oplus)\), so there are exactly two in \(\mathcal R_b\).

Only the first ambient expansion supplies a primitive. Only the second argument uses the arbitrary orbit predicates. Their roles are compatible because the common reduct has the relation \(Q\). Combining their full languages would lose the obstruction.

\textbf{The growth and integration hypotheses.} To compare Theorem~11.1 with \cite{TG} we must distinguish \(\mathcal S\), the difference structure \(\mathcal R_b\), and the expansion \((\mathcal R_b,\vartheta)\) by the ordered-group isomorphism \(\vartheta:(\mathbb R,<,\oplus)\to(\mathbb R,<,+)\). We recall the argument of \cite[Corollary~5.4]{29}. The relation \(Q(d,w,w,w_0)\) defines a function
\[
 d(w)=b^{-1}(2b(w))=X(2b(w)+n_0).
\]

For each fixed \(j\) we have \(b(E^{\circ j}(w))=b(w)+j<2b(w)\) eventually. Taking \(j=2m\) and using \(E^{\circ2}>\exp\) on a ray gives \(d(w)>\exp^{\circ m}(w)\) eventually. Thus \(\mathcal R_b\) already fails exponential boundedness, as does every expansion of it. Bounded shifts give no formula in \(\mathcal S\) for a shift of size \(b(w)\) growing with \(w\).

Closure under asymptotic integration means that for each eventually nonzero definable \(h\) some definable \(f\) satisfies \(f'\sim h\) on a tail. In \(\mathcal R_b\), \(Q(v,w,c,w_0)\) defines \(v=b^{-1}(b(w)+b(c))\). For fixed \(w\) its right derivative with respect to \(c\) at \(w_0\) is \(b'(w_0)/b'(w)\). Thus \(b'\) is definable with a real parameter. In the one-coordinate base \(\mathcal S\) the identity \(\partial_u^+\Phi(w,0)=1/b'(w)\) gives the same definability.

Suppose either structure defines \(f\) with \(f'\sim b'\). Integrating \((1-\epsilon)b'<f'<(1+\epsilon)b'\) on a tail and dividing by \(b(w)\to\infty\) gives \(f\sim b\). In particular \(f(w_i)\sim i\). Every set definable in either structure is definable in \(\mathcal S^\sharp\), so the set of ratios of positive values of \(f\) on the orbit is definable there. It is countable and dense in \((0,\infty)\), since \(f(w_{\lfloor aj\rfloor})/f(w_j)\to a\) for each \(a>0\). This contradicts Theorem~9.1.

Thus \(b'\) witnesses failure of closure under asymptotic integration in both structures. By \cite[Theorem~3.1]{29}, \(\mathcal S\) is exponentially bounded, but its Pfaffian closure is not \cite[Corollary~5.2]{29}. Indeed, the primitive constructed in the proof of Theorem~11.1 gives \(B\) there, hence also \(X\), whose growth was established in Section~7.1. This illustrates the criterion cited in \cite[Section~1.1]{CKP} as \cite[Corollary~2]{MSp}. For the distinct application to ordered-group isomorphisms, \cite[p.~2]{TG} refers to \cite[Proposition~3]{MSp}.

Both sufficient conditions in \cite[Propositions~1 and 2]{TG} are formulated for the expansion by an isomorphism of ordered groups onto \((\mathbb R,<,+)\). Here \((\mathcal R_b,\vartheta)\) is interdefinable with \((\mathbb R_{\exp},b)\) by restriction to the positive half-line and odd extension. The growth calculation excludes the hypothesis of Proposition~1 there. Proposition~2 as stated would also exclude closure under asymptotic integration there by Theorem~11.1. The witness \(b'\) for \(\mathcal R_b\) and \(\mathcal S\) no longer works in this expansion, where \(b\) itself is an exact primitive. Neither proposition is used to prove Theorem~11.1.

\subsection{11.2. Removing the periodic part}\label{removing-the-periodic-part}

The same separation explains \cite[Proposition~5.1]{30}. Put
\[
 \mathcal R_0=(\mathbb R,<,+,\alpha^{-1}\circ H,P|_{[0,1]}).
\]

On a tail \(\alpha^{-1}\circ H=B\circ g^{-1}\circ X\) by Lemma~3.3. Compact pieces of \(\alpha\) are obtained by translating the expression \(A\circ g\circ X\) from late compact intervals. Compact pieces of its inverse follow by reversing the graph. The Pfaffian closure used above defines the tail expression and the bounded initial graph, so \(\mathcal R_0\) is o-minimal. With the time integers it defines the full periodic extension of \(P\) and then \(H\). Conversely Section~3 recovers all these data in \(\mathcal M\). Thus \(\mathcal M\) and \((\mathcal R_0,\mathbb Z)\) are interdefinable with parameters.

This reduction alone would not prove the negative theorem. The real field is o-minimal and adjoining the integers to it defines a dense countable set. Even here \(\mathcal R_0\) admits a definable bijection from a bounded interval to a ray by inverting the small displacement of \(\alpha^{-1}\circ H\) on a late ray. The displacement tends to zero, is eventually nonzero by (14), and is ultimately strictly monotone by o-minimality. Such a bijection is called a pole. The uniform bound in Theorem~10.2 is what controls the expansion by the integers.

\subsection{11.3. An order cut is weaker than an equality}\label{an-order-cut-is-weaker-than-an-equality}

We state the interpolation result of \cite[Appendix B]{31} with its quantifiers. Fix an o-minimal expansion of \(\mathbb R_{\mathrm{an}}\). Suppose there exist a sufficiently large integer \(n_0\), a strictly increasing sequence \(w_k\to\infty\) and a single definable family \(G\) such that (23), with \(\theta\) replaced by \(u\), holds for every \(0\le u<1\) and every \(k\ge0\). This is Hypothesis (A) of \cite{31}. The sequence is external and need not be the orbit of Section~10. Neither sparsity nor exponential boundedness is assumed here. For fixed \(u\in[0,1)\), eventual monotonicity shows the limit of \(G(u,w)-u\) is \(P(u)\) by looking along the samples. Put
\[
 D_G(u,w)=G(u,w)-u-P(u),\quad
 U_0(w)=-\log|D_G(0,w)|,
\]
\[
 \tau_u(y)=-\log|D_G(u,U_0^{-1}(y))|,\qquad 0\le u<1.
\]

The successor \(s(w_k)=w_{k+1}\) on a tail and definability of the exponential in this base are supplied by \cite[Proposition~2.6]{27}. The function \(U_0\) increases to infinity on a tail by (5) and o-minimality. Put \(S=U_0\circ s\circ U_0^{-1}\), extend by \(\tau_{1+u}=\tau_u\circ S\) for \(0\le u<1\), and put \(\tau_2=S^{\circ2}\).

We use the normal form, order comparison and finite-difference results of \cite[Theorems B.1, B.5 and Corollary B.7]{31} as inputs. They yield a smooth increasing lift \(\lambda_G\) with \(\lambda_G(0)=0\), positive derivative and \(\lambda_G(u+1)=\lambda_G(u)+1\). For \(0<u,v<1\) the order cut is
\[
 c(u,v)=\lambda_G^{-1}(\lambda_G(u)+\lambda_G(v)).
\]

For fixed \(a<c(u,v)<a'\) in \([0,2]\), eventually \(\tau_a<\tau_u\circ\tau_v<\tau_{a'}\). This determines the cut while leaving comparison at the cut open. With
\begingroup\postdisplaypenalty=10000
\[
 r(v)=\frac{\lambda_G'(v)\alpha'(0)}{\lambda_G'(0)\alpha'(v)},\qquad
 D_{u,v}=\tau_u\circ\tau_v-\tau_{c(u,v)},
\]\endgroup
the finite-difference result gives boundedness of \(D_{u,v}\) precisely for \(r(v)=1\). The aligned case \(\lambda_G=\alpha-\alpha(0)\) in the normal form provides a single increasing coordinate \(\Xi_G\) on a tail satisfying \(\Xi_G(\tau_a(y))=\Xi_G(y)+\lambda_G(a)\) simultaneously for \(0\le a\le2\).

\textbf{Corollary~11.2} (\cite[Theorem B.8]{31}). If the difference at the cut is bounded for each fixed interior pair on a tail depending on that pair, composition is exact on a common tail for the entire closed square. No exponential boundedness assumption on this interpolation base is needed.

\emph{Proof.} Every interior \(v\) occurs as an inner phase, so \(r(v)=1\) for all of them. By continuity \(\lambda_G'\) is a constant multiple of \(\alpha'\) throughout a period. Both integrate to one, and \(\lambda_G(0)=0\). Thus the lift is aligned. Translation by a nonnegative \(\lambda_G(a)\) preserves the coordinate ray. Applying the simultaneous identity twice and using injectivity proves the conclusion, including the endpoints.~\(\square\)

It even suffices to assume exact equality of germs for the interior pairs with \(c(u,v)<1\) \cite[Theorem B.8, condition 5]{31}. For any \(v\in(0,1)\) choose \(u>0\) so small that \(\lambda_G(u)+\lambda_G(v)<1\). This puts the cut below one and forces \(r(v)=1\) by the same fixed-pair criterion. The preceding proof then applies.

In particular the ordinary law \(\tau_u\circ\tau_v=\tau_{u+v}\) cannot hold as germs for every positive pair with \(u+v<1\). It would force the cut to be \(u+v\), hence local additivity of \(\lambda_G\) and \(\lambda_G=\mathrm{id}\) by continuity and normalization. Each \(v\) admits such a small \(u\), so again \(r(v)=1\), forcing \(P\) constant. This contradicts Theorem~3.4. The passage to a common tail uses the normal form. An intersection of uncountably many tails need not contain any point.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<6\baselineskip\newpage\fi
\section{12. Consequences of the boundary theorem}\label{consequences-of-the-boundary-theorem}

\subsection{12.1. Countable observations}\label{countable-observations}

Every countable definable time set is nowhere dense. Indeed its interior is empty, so its closure equals its boundary. An interval in that closure would persist through every derivative, contradicting (2). In particular the image of any definable partial map from \(\mathbb Z^k\) to time is nowhere dense. This assertion applies also to a countable definable set of field values, after restricting a proposed dense interval and transporting it by a field translation followed by \(Y^{-1}\).

The distinction between coding and evaluating rational pairs is especially transparent in \(\mathcal M^\natural\). Every desired relation on integer pairs is named. Yet the relation \(nt=m\) with variable integers and a real time cannot be defined on \(0\le m\le n\), \(n>0\). Projecting to \(t\) would give a countable set dense in \([0,1]\). A family of correct products on boxes growing without bound would also define the whole graph by taking the union over its parameter. This argument requires that the domains of correctness be specified in the family.

Even a uniform family of finite sets \(D_n\subseteq[0,1]\) with covering radius tending to zero is impossible. Their union would be countable and dense. An apparent exception might be a map with value \(nt\) only on the small domain \(0\le nt\le1\). If that domain is definable, its right endpoint is \(1/n\). Restricted multiplication on the unit square then gives every \(m/n\) for \(1\le m\le n\) as the solution of \(x(1/m)=1/n\). Thus the domain by itself already causes a contradiction.

There is a version independent of the enriched language. If the basic structure with nonconstant drift defines the sequence \(h_n=1/n\) in time, then \(1/\phi(h_n)\sim n/c_a\) in \(K\). On \([m,2m]\) this sequence has gain \(m/c_a+o(m)\) and maximum positive step \(o(m)\). To see uniformity write \(b_k=k/c_a+k\epsilon_k\), where \(\sup_{k\ge m}|\epsilon_k|\to0\). Every positive step on the block is at most \(1/c_a+4m\sup_{k\ge m}|\epsilon_k|\). Theorem~6.2 gives multiplication. This proof needs only \(h_n\sim1/n\) and will be used in Section~13.

\subsection{12.2. Invariant sets without a field transfer}\label{invariant-sets-without-a-field-transfer}

\textbf{Proposition~12.1} (\cite[Corollary~4.3]{30}). There is no \(\mathcal M^\natural\)-definable set \(D\) with both \(D\) and its complement unbounded above satisfying \(t\in D\iff Rt\in D\) eventually.

\emph{Proof.} The boundary is unbounded because an open ray without boundary would be connected and monochromatic. It is countable by the finite discrete decomposition, since a discrete subset of the line injects into a countable basis by isolating neighborhoods. The homeomorphism \(R\) carries sufficiently late boundary points to boundary points. Starting from one of them gives the external sequence
\begingroup\postdisplaypenalty=10000
\[
 t_j=B(x+j|\delta|)\longrightarrow\infty,\qquad
 t_{j+1}-t_j\longrightarrow0
\]\endgroup
by Lemma~3.1. The first-crossing argument of Section~6.2 makes its fractional parts dense in the unit interval. The fractional parts of the \emph{whole boundary} are a definable countable set containing them, impossible by Section~12.1.~\(\square\)

In particular a forward orbit from a fixed late point cannot be definable. It would be discrete and unbounded with an unbounded complement, and injectivity of \(R\) gives eventual invariance. The proof does not take first-order transitive closure. It uses the external orbit solely to witness density inside a larger definable set.

There is a useful consequence for the equation of \cite{26}. Suppose a definable field-valued \(V\) satisfies
\[
 V(Rt)=V(t)+|\delta|.
\]

Externally \(h(x)=V(B(x))-x\) is eventually periodic. If it has two distinct values, choose a field threshold strictly between them. Although \(V-U=h(X)+o(1)\), simply thresholding this difference need not give exact invariance at phases near the threshold. Theorem~2.2 of \cite{26} handles this problem even for irregular solutions. In the present analytic setting one can see the required rigidity directly in the enriched structure, as follows.

If \(h\) takes values strictly above and below the threshold at two phases, \(V-U\) eventually does the same along the two interlaced progressions in \(x\). The corresponding times go to infinity with successive gaps tending to zero. Between consecutive times of opposite membership in the definable threshold set there is a boundary point, possibly an endpoint. Choosing one in each such closed interval gives a nondecreasing unbounded sequence of boundary points with gaps tending to zero. Its fractional parts contradict Section~12.1 exactly as above. Thus \(h\) is constant. That constant equals the field limit of \(V-U\), and subtracting it recovers \(X\) as a field-valued function on the tail. Conversely such an \(X\) solves the equation. This dichotomy does not deduce nonexistence of a solution merely from failure of \(\mathsf M\). The field-valued \(X\) would still not be an additive identification of time.

\subsection{12.3. Uniformity over sequences}\label{uniformity-over-sequences}

\textbf{Theorem~12.2} (\cite[Theorem~12.2]{31}). For every \(\mathcal M^\natural\)-definable family \(b^s\) of field sequences on a common tail of the time integers there is an \(\varepsilon_0>0\) with \(h\ge\varepsilon_0 g\) on every positive-gain block, uniformly in \(s\).

\emph{Proof.} First, from every nonempty fiber of a definable family of unary sets retain a definable nonempty countable subset uniformly. If the interior is empty retain everything by d-minimality. Otherwise take midpoints of bounded components of the interior, one unit inside a ray from its finite endpoint, and zero for the whole line. The interval between any two points tests component membership. The intervals are disjoint and each contains a rational, so there are at most countably many. For tuples perform the construction on the first projection and then on each remaining fiber over the selected points. For quotient sorts select on representatives and project.

If the assertion fails, for each sufficiently large time integer \(j\) the definable set of triples \((s,m,n)\) with positive gain and \(Q<1/Y(j)\) is nonempty. Apply the selection just proved. The union of the retained triples is countable and definable. Form (12) on all these blocks. This is a countable definable set in \(K\), dense in \((0,1)_K\) by the first-crossing argument since \(Y(j)\to\infty\). Section~12.1 rules it out.~\(\square\)

The selection step cannot be omitted by taking the union over the entire parameter space. Such a union may already contain an interval. Nor can one take a common \(\varepsilon_0\) over all formulas. For fixed \(d\) prescribe the first \(d+1\) entries to be the field numerals \(0,\ldots,d\) and keep the sequence constant afterwards. These finitely many cases yield \(Q=1/d\). The impossibility concerns varying \(d\) within a single definable family.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<6\baselineskip\newpage\fi
\section{13. What changes for smooth clocks?}\label{what-changes-for-smooth-clocks}

\subsection{13.1. A common smooth coordinate}\label{a-common-smooth-coordinate}

Keep the analytic \(B\) and the conjugacy of Section~7. Define \(A_0=B\circ g^{-1}\) on a sufficiently late ray. Conjugacy proves its Abel equation for \(E_p\), and its derivative is positive. Its transition is
\[
 H_0(t)=t+\eta(t),\qquad \eta(t)=B(g^{-1}(X(t)))-t.
\]

Both \(A_0\) and \(B\) are definable in the o-minimal Pfaffian closure used in Section~11. Also \(\eta(t)\to0\) by (14) and the boundedness of \(B'\). If \(A_0\) were analytic on a tail, Theorem~3.4 would contradict this constant limiting drift. This is \cite[Corollary~5.4]{30}. Joint definability is asserted in an expansion of the real field. It does not by itself decide multiplicative definability in every reduct of that expansion.

Choose a new finite endpoint \(c\) strictly inside the common domain of the late formulas, large enough for \((c,\infty)\) to be invariant under both maps. The restrictions of \(A_0\) to compact subintervals of \([c,\infty)\), including those with endpoint \(c\), are available in \(\mathcal S\) via compact restrictions of \(B\) and the inverse graph of \(g\). The proof of Lemma~10.1 and Theorem~10.2 therefore also gives the boundary bound for this transition after naming all time integer predicates and restricted analytic functions. Here the integer predicate is added explicitly. The constant drift does not give it by the lattice argument.

\subsection{13.2. Encoding reciprocals by flat contact}\label{encoding-reciprocals-by-flat-contact}

We give a second choice following \cite[Proposition~5.2]{30}, with the last step via finite blocks as in \cite{31}. The function \(\eta\) is eventually nonzero by \(\kappa(x)\sim-\delta e^{-x}\) and tends to zero. By o-minimality in the closure it is eventually strictly monotone. The next point is smooth flatness under reciprocal reparametrization.

Write \(g^{-1}(x)=x+k(x)\). From \(k=-\kappa\circ g^{-1}\) and (14), \(k=O(e^{-x/4})\). The first inverse derivative is \(1/(1+\kappa'\circ g^{-1})\). For order \(j\ge2\) differentiate \(g(g^{-1}(x))=x\) and isolate the highest derivative with coefficient \(g'(g^{-1}(x))\) bounded away from zero. Every remaining term contains a derivative of \(\kappa\) and bounded lower inverse derivatives. Hence \(k^{(j)}=O_j(e^{-x/4})\) also for \(j\ge1\). Now
\[
 B(x+k(x))-B(x)=k(x)\int_0^1B'(x+sk(x))\,ds.
\]

All derivatives of the integral are bounded by the fixed-order estimates \(B^{(j)}(x)=O_j(x^{-j})\) for \(j\ge1\) in \cite[Lemma~2.3]{29}. These also follow by induction from \(B(y)=B(L_q y)+1\), differentiating on successive fundamental intervals and absorbing the top derivative with factor \((y+q)^{-j}\). By Lemma~3.1, \(1/B'\) has at most polynomial growth, and its successive derivatives do as well by the quotient rule. Each time differentiation applies \((1/B'(x))d/dx\). Thus for every fixed \(j\),
\[
 \eta^{(j)}(t)=O_j(e^{-X(t)/5}).
\]

Since \(B(x)=O(\log x)\), these bounds decay faster than every inverse power of time. All derivatives of \(f(u)=\eta(1/u)\) on the right tend to zero at zero by the chain rule. Extending by zero to the left gives a smooth flat function.

Choose a smooth cutoff \(\psi\) equal to one up to one and zero from two onwards. Set \(P_*(u)=\psi(Nu)f(u)\) for \(0<u<2/N\) and zero on the rest of a period, then extend periodically. Choose \(N>2\) large enough for the entire construction. Flatness at zero and the cutoff at \(2/N\) give smooth matching. The derivative satisfies
\begingroup\postdisplaypenalty=10000
\[
 \|P_*'\|_\infty\le N\|\psi'\|_\infty\sup_{[0,2/N]}|f|
     +\|\psi\|_\infty\sup_{[0,2/N]}|f'|<1/2
\]\endgroup
for large \(N\). Write \(\alpha_*=\mathrm{id}+P_*\) and \(A_*=\alpha_*\circ A_0\). This is a positive-derivative smooth coordinate by unit equivariance. Its transition \(H_*=\alpha_*(t+\eta(t))\) has limiting displacement \(P_*\) by boundedness of \(\alpha_*'\). That displacement is nonconstant.

The transition defines the time integers and \(P_*\) by Section~3. It now defines \(\eta=\alpha_*^{-1}\circ H_*-\mathrm{id}\). Fix \(n_1\ge N\) in the interval of strict monotonicity of \(\eta\) extending to infinity. For \(n\ge n_1\) the equation
\begingroup\postdisplaypenalty=10000
\[
 P_*(u)=\eta(n),\qquad 0<u\le 1/n_1
\]\endgroup
has exactly the solution \(1/n\). The bound uses one fixed parameter. Section~12.1 and Theorem~6.2 give \(\mathsf M\). This deduction uses the type-A result \cite{HT} through Lemma~6.1 and avoids the open-core theorem \cite{HW}. There is no claim here that a flat point alone forces multiplication. The construction matches two whole germs.

\subsection{13.3. An isolated contact}\label{an-isolated-contact}

The preceding cutoff leaves a whole interval where \(1+P_*'=1\). In \cite[Proposition~12.3]{31} a different smooth example has only finitely many such phases on a period, with flat contact at zero. The least \(u_n\in[0,1]\) satisfying \(H'(n+u_n)=1\) lies strictly between \(1/(n+1)\) and \(1/n\) eventually. We use this crossing estimate as a quoted fact. The derivative equality is a slope comparison, and least-solution selection is an order formula. Squeezing gives \(u_n\sim1/n\), so the calculation of Section~12.1 applies unchanged. Exact reciprocal identities can thus be weakened in this proof to relative errors tending to zero. Finiteness of the limiting level set alone does not imply the analytic obstruction.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<6\baselineskip\newpage\fi
\section{14. Relation to earlier results and remaining questions}\label{relation-to-earlier-results-and-remaining-questions}

\subsection{14.1. Where the arguments overlap}\label{where-the-arguments-overlap}

The overview \cite[especially Section~5]{S} compares reconstruction across several mathematical settings. Its discussion of transitions already includes the loss of the time product and the distinction between interpreting a field and identifying its additive scale. The present survey restricts the discussion to this one problem and follows the actual transformations of variables. The following guide distinguishes shared conclusions from the steps required to reach them.

\begingroup\small\renewcommand{\arraystretch}{1.19}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.27}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.53}}@{}}
\toprule
\begin{minipage}[b]{\linewidth}\raggedright
Sources
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Shared conclusion or method
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Additional hypothesis or step
\end{minipage} \\
\midrule
\endhead
\bottomrule
\endlastfoot
\cite{PC}, \cite{Ju}, \cite{TKG}, \cite{5} & Comparisons at large heights & A phase law gives a lattice only after nonconstancy. The proof in Section~3 uses the fixed-disk method and a preperiodic point. \\
\cite{Ju2}, \cite{Ju3}, \cite{11} & Circle maps and phase regularity & Section~3.2 derives positivity from a product of derivative ratios. The mixed-base construction requires attention to where the logarithmic chain stops. \\
\cite{CKP}, \cite{5} & Analytic incompatibility & If \(A-B\) has a limit in the extended real line, then \(p=q\). Nowhere analyticity is stronger. \\
\cite{11}, \cite{13}, \cite{15} & Growth tests and a local field & Unit recovery uses the residual width. The exponential uses derivative classes. Slow clocks need the time integers in our proof. \\
\cite{21}, \cite{26}, \cite{28} & Criteria for a time product & The quantifiers range over one family of germs, one eventually invariant set or one family of interval observations, respectively. \\
\cite{27}, \cite{29} & Standard interpolation and group coding & The conditional reduction is in \cite{27}. Bounded shifts with a growth theorem supply the base in \cite{29}. \\
\cite{FM}, \cite{Fast}, \cite{MT}, \cite{29} & Preservation of tame unary behavior & The orbit has definable successor. Equation (17) gives the sharper arity bound. \\
\cite{28}, \cite{29}, \cite{30} & Control of analytic profiles & The joint base with conjugacy and the carry construction are needed for the proof given here. \\
\cite{30}, \cite{31} & Failure of multiplication for analytic pairs & A family bound on normalized gains needs countable selection in addition to the single-sequence test. \\
\end{longtable}\endgroup

\textbf{Deductions in this survey.} Formula (22) records the arity cost implicit in the four-endpoint comparison of \cite[Theorem~4.1]{29}. The argument for \(h_n\sim1/n\) in Section~12.1 isolates the estimate used for the specific crossings in \cite[Proposition~12.3]{31}. The interlacing proof for \(V\) in Section~12.2 gives an alternative derivation of the constant-error conclusion of \cite[Theorem~2.2]{26} under the additional boundary information of \cite{30}. These are deductions from the cited arguments. We make no separate priority claim.

There is no circular use of \cite{31} in the analytic conclusion. The route from Input~7.1 through Theorems~8.1 and 9.1 to Theorem~10.2 never uses the block criterion or the rigidity of interpolation. In the other direction Theorem~12.2 does use Theorem~10.2. Likewise the two-group consequence uses only the one-coordinate bounded-shift input of \cite{29}. Its argument does not require the transition theorem.

Fu \cite{Fu} studies the addition of an analytic transexponential function to \(\mathbb R_{\mathrm{an},\exp}\) and reduces o-minimality to a regular-value condition for associated systems. This conditional reduction concerns the full rapid function. Our use of \cite{CKP} in Section~7 concerns a smooth-family criterion and the distinct problem of bounding growth in a language with only bounded shifts and a conjugacy.

The one-coordinate o-minimality theorem of \cite{CKP} applies to every analytic \(B\) considered here. Put \(a=0\) for \(q\le1\) and \(a=x_q\) for \(q>1\). On \((a,\infty)\) we have \(E_q(x)>x\), so every forward orbit escapes to infinity. A finite limit would be a fixed point. For \(x>a\) define
\begingroup\postdisplaypenalty=10000
\[
 \widetilde B(x)=B(E_q^{\circ n}(x))-n
\]\endgroup
for any \(n\) large enough to reach the original tail. Equation (1) gives independence of \(n\), agreement on the overlap and uniqueness among Abel extensions. Using the same \(n\) near \(x\) proves analyticity and positivity of the derivative by the chain rule. Using \(n+1\) at \(x\) and \(n\) at \(E_q(x)\) gives the Abel equation.

By \cite[Theorem~1.1 and Remark~1.3]{CKP}, adjoining \(\widetilde B\) on \([a+1,\infty)\) to \(\mathbb R_{\mathrm{an}}\) preserves o-minimality. Any compact initial piece needed on our original closed ray is restricted analytic after rescaling. Thus bounded shifts and equality of differences for this one coordinate each give o-minimal reducts. This reasoning treats the coordinates separately, as required by \cite[Corollary~8.4]{CKP}. It gives no exponential bound by inheritance. The larger structure defines \(X\), which outruns every fixed exponential iterate as shown in Section~7.1. The smaller shift structure of \cite{29} satisfies the bound. The difference structure of Section~11 is another reduct of the full-coordinate expansion. It retains transexponential growth by \cite[Corollary~5.4]{29}, even though the orbit argument excludes \(b\).

Walsberg \cite[Question~3.5]{Wa} starts with an o-minimal expansion of the real field and an ordered abelian group law definable on the line. He asks whether there is a definable isomorphism of ordered groups onto \((\mathbb R,<,+)\) or \((\mathbb R_{>0},<,\cdot)\). The map must preserve both the order and the group law. The sufficient condition there involving exponential boundedness of the Pfaffian closure fails here since the function \(d\) of Section~11.1 is already definable in \(\mathcal R_b\). In \(\mathbb R_{\exp}\) the two targets are definably isomorphic by the exponential. Hence the group of Theorem~11.1 admits neither target in its stated structure. This observation is compatible with results on continuous isomorphisms in larger o-minimal structures \cite{On}. The external homeomorphism \(\vartheta\) is already an isomorphism, and adjoining the coordinate as in the first half of the proof makes it definable. The counterexample concerns the language in which the group itself was presented.

An adjacent question concerns total linear maps after expanding an ordered group by a sparse predicate. Savatovsky \cite[Section~5]{Sa} studies this issue in a semibounded setting. The restricted product in our enriched language might suggest applying semibounded results directly. But Section~11.2 gives a pole, and the asymptotic family condition in \cite{21} concerns entire families of limiting increments. Thus the distinction between an individual definable scalar and an infinite family survives even though the hypotheses of the two approaches differ.

\subsection{14.2. Three questions with different missing steps}\label{three-questions-with-different-missing-steps}

\textbf{Intermediate regularity.} Can the analytic hypothesis on \(B\) in Input~7.1 be relaxed to a specified quasianalytic class while retaining the growth bound for the joint structure? For \(A\) alone \cite[Corollary~4.2]{30} already gives a sufficient condition. Its two compact restrictions in Section~10 must be definable in the same base, with the corresponding endpoint control. The isolated-contact example excludes a replacement by mere finiteness of a limiting level set. A proof for less regular \(B\) would have to control bounded shifts and the simultaneous replacement of jets.

\textbf{Exact inverse-coordinate recovery.} For a given analytic pair, when does the transition define the numerical \(X\) into \(K\)? Section~12.2 reduces this to solvability of one translation equation. The \(o(1)\) approximation (9) is insufficient by itself. If \(V\) were available it would eliminate the error along each spatial progression. The failure of a time product only excludes solutions carrying a nonconstant periodic error. An argument deciding solvability would have to address the constant-error branch separately.

\textbf{Quantitative projection.} What is the least possible loss of rank under one real projection for the arrays of Section~9? Equation (22) supplies a finite upper bound in terms of an actual representation. It gives neither a matching lower bound for quantified formulas nor a minimal representation for the coding of \(H\). The positive-gap test compares four endpoints. Determining whether an equivalent description uses fewer sample entries would already sharpen the estimate before any optimization of analytic data.

The separation in Survey theorem 1.1 can finally be expressed by two maps. The transition defines \(t\mapsto Y(t)\), an increasing bijection of tails with a very accurate difference. It cannot define the normalized additive map \(t\mapsto t_K\) on the whole line. The first map is sufficient to determine the spatial parameters. The second would turn a countable table of integer pairs into a dense subset of a time interval.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<6\baselineskip\newpage\fi
\section{Appendix. Proof dependencies and conventions}\label{appendix.-proof-dependencies-and-conventions}

\subsection{A.1. Scope of the quoted inputs}\label{a.1.-scope-of-the-quoted-inputs}

The following inventory specifies which parts of the longer proofs are needed if this survey is read independently of the original series.

\begin{itemize}
\tightlist
\item
  Sections~3--5 derive the estimates, nonanalyticity, unit, slope interpretation, exponential and parameter formulas directly. The complex argument uses the classical two-constants and Hadamard factorization theorems. It avoids assuming the parameter rigidity theorem of \cite{CKP}.
\item
  The implication from dense orders to multiplication uses the field-type implication in \cite{HT}. The basic block argument does not require the full closed-discrete-set theory of \cite{Hi}. The finite-slope, width, algebraic-branch and uniform translate theorems are comparisons quoted from \cite{21,28,31}.
\item
  Input~7.1 is the principal dependency. Section~7 checks the leading jet determinant, finiteness from the class bound and the perturbation count. The construction of the quasianalytic weight, quantitative jet inversion, separation of several orbits, Hermite replacement and valuation dimension estimates are used through the cited results. No independent proof of the entire regular-system theorem is asserted.
\item
  Sections~8--10 derive the rank theorem and transfer from Input~7.1 with ordinary o-minimal cell decomposition. The optional group and drift-removal arguments use \cite{Sp}. The order-cut consequence uses the normal form and fixed-pair estimates in \cite{31}. Neither of these optional arguments proves the existence of the joint base.
\item
  The cutoff example uses the derivative bounds in Input~7.1 and \cite{29}. The isolated-contact estimate is quoted separately. The cutoff construction supplies an exact reciprocal graph. For the isolated contact we use only the asymptotic scale of the crossing.
\end{itemize}

\subsection{A.2. Signs, domains and limiting operations}\label{a.2.-signs-domains-and-limiting-operations}

Throughout \(\delta=q-p\) as in the translation calculation of \cite{15}. The parameter called \(\delta\) in \cite{30} is \(p-q\). The symbol \(P\) is the limiting displacement, \(\alpha=\mathrm{id}+P\) the lift and \(g\) the change of spatial argument. The letter \(r\) in the width calculation denotes an absolute residual, in Section~11.3 a normalized density ratio, and in boundary statements a nonnegative integer. These uses are local. In Section~2.1, \(S\) is the local linearizing function, \(\lambda=\log b\) and \(\lambda_r\) is a fixed-point multiplier. Section~6.5 uses \(\lambda\) for a rational dilation factor. In Section~11.3, \(S\) is the conjugated successor and \(\lambda_G\) is the normalized lift for the interpolant. The half-width \(W(t)\) in Section~3 and the observations \(W_\xi\) in Section~6 are unrelated. The threshold \(T(u)\) in (18) is local to the proof of Theorem~8.1. Elsewhere \(T\) denotes the signed translation in (10). The compact space \(K_d\) of gap tuples is unrelated to the slope field \(K\). The primitive \(J\) in Section~5.3 yields the additive conversion of Proposition~1.2 only after composition and normalization.

A limit in a definable ordered sort is expressed by the usual tolerance and threshold formula in the corresponding sorts. Sequences of integer translates used before the lattice proof are external devices for identifying limits. A fixed finite iteration can always be expanded into finitely many graph formulas. No formula for an iterate with a variable integer index is presumed. In the coding proof arbitrary subsets of powers of the orbit refer only to index data. The external identification of the code domain with the time line is never used as a named function.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<6\baselineskip\newpage\fi
\section{AI assistance}\label{ai-assistance}

ChatGPT (GPT-6.3 Astra) was used for literature comparison, mathematical derivations, proof checks, examples, drafting and revision. Codex was used to prepare and check the LaTeX source and PDF. Claude Opus 5.6 and Gemini 3.1 Pro reviewed three successive drafts and checked the typography and formatting of three subsequent drafts. Their comments informed corrections to cross-references and revisions of the historical discussion, notation and proof details. The manuscript is primarily AI-generated. The proof dependencies above specify the results taken from the literature.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<6\baselineskip\newpage\fi
\section{Notes on citations}

Numbered citations retain the numbering of the overview \cite{S}. Lettered entries identify the overview and related literature. Hexagon links point to the article records. For the Hexagon papers, theorem numbering follows the editions consulted on 2 January 2027, namely version 2 of \cite{1,5,11,13,15,21} and version 1 of \cite{26,27,28,29,30,31,S}.


\begin{thebibliography}{MTXX}
\small\raggedright\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}
\bibitem[1]{1} E. Kato, \href{https://hexagonmath.org/2612.06091}{Abel functions for exponential maps: Kneser's construction, sharp growth and analytic dependence}, Hexagon 2612.06091 (2026).
\bibitem[5]{5} E. Kato, \href{https://hexagonmath.org/2612.08229}{Change of base in tetration defines the integers}, Hexagon 2612.08229 (2026).
\bibitem[11]{11} E. Kato, \href{https://hexagonmath.org/2612.10405}{Scales of exponential Abel transitions: Uniform recovery of the unit and criteria for multiplication}, Hexagon 2612.10405 (2026).
\bibitem[13]{13} E. Kato, \href{https://hexagonmath.org/2612.10576}{Beyond the halving scale of exponential Abel transitions}, Hexagon 2612.10576 (2026).
\bibitem[15]{15} E. Kato, \href{https://hexagonmath.org/2612.10843}{Interpreting the real exponential field and recovering parameters from Abel transitions}, Hexagon 2612.10843 (2026).
\bibitem[21]{21} E. Kato, \href{https://hexagonmath.org/2612.12010}{Definable families of slopes and centralizers of Abel time changes}, Hexagon 2612.12010 (2026).
\bibitem[26]{26} E. Kato, \href{https://hexagonmath.org/2612.13354}{Recovering multiplication from Abel transitions via invariant sets and difference relations}, Hexagon 2612.13354 (2026).
\bibitem[27]{27} E. Kato, \href{https://hexagonmath.org/2612.13465}{Sparse interpolation of Abel transitions and the o-minimal two-group question}, Hexagon 2612.13465 (2026).
\bibitem[28]{28} E. Kato, \href{https://hexagonmath.org/2612.13434}{Quasianalytic phases and uniform level bounds for translates of Abel transitions}, Hexagon 2612.13434 (2026).
\bibitem[29]{29} E. Kato, \href{https://hexagonmath.org/2701.00083}{Finite Abel shifts and the o-minimal two-group question}, Hexagon 2701.00083 (2027).
\bibitem[30]{30} E. Kato, \href{https://hexagonmath.org/2701.00111}{Definable sets and multiplication for exponential Abel transitions}, Hexagon 2701.00111 (2027).
\bibitem[31]{31} E. Kato, \href{https://hexagonmath.org/2701.00227}{Growth tests on finite intervals and rigidity of interpolation for Abel transitions}, Hexagon 2701.00227 (2027).
\bibitem[BS]{BS} A. Berarducci and T. Servi, \href{https://doi.org/10.1016/j.apal.2003.08.001}{An effective version of Wilkie's theorem of the complement and some effective o-minimality results}, Ann. Pure Appl. Logic 125 (2004), 43--74. Numbering follows the manuscript dated 11 August 2003.
\bibitem[CKP]{CKP} A. Chernikov, E. Kaplan and A. Padgett, \href{https://arxiv.org/abs/2612.33644v1}{A transexponential o-minimal structure}, arXiv:2612.33644v1 (2026).
\bibitem[Fast]{Fast} H. Friedman and C. Miller, \href{https://doi.org/10.2178/jsl/1120224720}{Expansions of o-minimal structures by fast sequences}, J. Symbolic Logic 70 (2005), 410--418.
\bibitem[FH]{FH} M. Farris and P. Hieronymi, \href{https://arxiv.org/abs/2606.02316}{Uniform Bounds in D-Minimal Structures}, arXiv:2606.02316 (2026).
\bibitem[Fj]{Fj} M. Fujita, \href{https://arxiv.org/abs/2408.12883}{There exists a d-minimal expansion of the \(\mathbb R\)-vector space over \(\mathbb R\) which defines every sequence}, arXiv:2408.12883 (2024).
\bibitem[FM]{FM} H. Friedman and C. Miller, \href{https://doi.org/10.4064/fm167-1-4}{Expansions of o-minimal structures by sparse sets}, Fund. Math. 167 (2001), 55--64.
\bibitem[Fo]{Fo} A. Fornasiero, \href{https://arxiv.org/abs/2107.04293}{D-minimal structures}, arXiv:2107.04293 (2021).
\bibitem[Fu]{Fu} Y. Fu, \href{https://arxiv.org/abs/2604.03477v2}{Towards Trans-Exponential O-minimal Expansion of \((\mathbb R,+,\cdot,0,1,<)\)}, arXiv:2604.03477v2 (2026).
\bibitem[Hi]{Hi} P. Hieronymi, \href{https://doi.org/10.1090/S0002-9939-10-10268-8}{Defining the set of integers in expansions of the real field by a closed discrete set}, Proc. Amer. Math. Soc. 138 (2010), 2163--2168. \href{https://arxiv.org/abs/0906.4972v2}{Preprint}. Theorem numbers refer to the preprint.
\bibitem[HT]{HT} P. Hieronymi and E. Walsberg, \href{https://doi.org/10.1007/s00029-021-00668-9}{A tetrachotomy for expansions of the real ordered additive group}, Selecta Math. (N.S.) 27 (2021), Art. 54. Fact numbering follows \href{https://arxiv.org/abs/1709.03150v3}{arXiv:1709.03150v3}.
\bibitem[HW]{HW} P. Hieronymi and E. Walsberg, \href{https://arxiv.org/abs/2612.28259}{A proof of Miller's conjecture}, arXiv:2612.28259 (2026).
\bibitem[Ju]{Ju} J. Justus, \href{https://doi.org/10.5281/zenodo.21346803}{A phase law for mixed-base tetration: logarithmic tails, cocycle structure, and singular asymptotics}, Zenodo (2026), Paper I. The manuscript is dated June 2026.
\bibitem[Ju2]{Ju2} J. Justus, \href{https://doi.org/10.5281/zenodo.21361967}{The mixed-base tetration phase map is a circle diffeomorphism}, Zenodo (July 2026), Paper II.
\bibitem[Ju3]{Ju3} J. Justus, \href{https://doi.org/10.5281/zenodo.21362206}{Stopped channels and offset alignment: De-conditionalizing the real-channel hypotheses for mixed-base tetration}, Zenodo (July 2026), Paper III.
\bibitem[Kn]{Kn} H. Kneser, \href{https://doi.org/10.1515/crll.1950.187.56}{Reelle analytische Lösungen der Gleichung \(\vartheta(\vartheta(x))=e^x\) und verwandter Funktionalgleichungen}, J. Reine Angew. Math. 187 (1950), 56--67.
\bibitem[Ko]{Ko} G. Kœnigs, \href{https://doi.org/10.24033/asens.247}{Recherches sur les intégrales de certaines équations fonctionnelles}, Ann. Sci. École Norm. Sup. (3) 1 (1884), supplément, 3--41.
\bibitem[Mi]{Mi} C. Miller, \href{https://doi.org/10.1017/9781316755860.012}{Tameness in expansions of the real field}, in \emph{Logic Colloquium '01} (2005), 281--316.
\bibitem[MS]{MS} C. Miller and S. Starchenko, \href{https://doi.org/10.1090/S0002-9947-98-02288-0}{A growth dichotomy for o-minimal expansions of ordered groups}, Trans. Amer. Math. Soc. 350 (1998), 3505--3521.
\bibitem[MSp]{MSp} C. Miller and P. Speissegger, \href{https://doi.org/10.2178/jsl/1190150053}{Pfaffian differential equations over exponential o-minimal structures}, J. Symbolic Logic 67 (2002), 438--448.
\bibitem[MT]{MT} C. Miller and J. Tyne, \href{https://doi.org/10.1305/ndjfl/1143468314}{Expansions of o-minimal structures by iteration sequences}, Notre Dame J. Formal Logic 47 (2006), 93--99.
\bibitem[On]{On} A. Onshuus, \href{https://arxiv.org/abs/2302.04251v5}{Continuous isomorphisms between groups definable in o-minimal expansions of the real field}, arXiv:2302.04251v5 (2025).
\bibitem[PC]{PC} W. Paulsen and S. Cowgill, Incompatible growth rates of the tetrations, Indian J. Math. 63 (2021), 127--141.
\bibitem[RSW]{RSW} J.-P. Rolin, P. Speissegger and A. J. Wilkie, \href{https://doi.org/10.1090/S0894-0347-03-00427-2}{Quasianalytic Denjoy--Carleman classes and o-minimality}, J. Amer. Math. Soc. 16 (2003), 751--777.
\bibitem[S]{S} E. Kato, \href{https://hexagonmath.org/2701.00948}{Recovering Mathematical Structure from Partial Information: Relative quantities, iteration, rigidity, and statistical identification}, Hexagon 2701.00948 (2027).
\bibitem[Sa]{Sa} A. Savatovsky, \href{https://arxiv.org/abs/2110.12407v1}{Defining new linear functions in tame expansions of the real ordered additive group}, arXiv:2110.12407v1 (2021).
\bibitem[Sp]{Sp} P. Speissegger, \href{https://arxiv.org/abs/math/9710220}{The Pfaffian closure of an o-minimal structure}, J. Reine Angew. Math. 508 (1999), 189--211.
\bibitem[TG]{TG} C. Miller and S. Starchenko, \href{https://people.math.osu.edu/miller.1987/tg.pdf}{Status of the o-minimal two-group question}, note dated 7 August 2003.
\bibitem[TKG]{TKG} \href{https://github.com/Lightrunnerwastaken/tetration-graph/blob/e4d865cba19c73e4154e361b5c7a150740d322f4/forschung/basiswechsel_phase_2026_11/kneser-base-change-phase.pdf}{The base-change phase of Kneser tetration}, unsigned AI-assisted research note in J. Justus, Tetration Knowledge Graph (November 2026), cited via \cite{5}.
\bibitem[Wa]{Wa} E. Walsberg, \href{https://arxiv.org/abs/2002.10508v1}{Generalizing a theorem of Bès and Choffrut}, arXiv:2002.10508v1 (2020).
\end{thebibliography}
\end{document}